\documentclass[10pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem}
\usepackage[letterpaper,margin=0.9in,headheight=15pt]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={The achromatic number of cubic residue graphs},
  pdfauthor={Axiom Math},
  pdfkeywords={achromatic number, complete colorings, cubic residues, finite fields, character sums}}
\title{The achromatic number of cubic residue graphs}
\author{Axiom Math}

\numberwithin{equation}{section}
\newtheorem{theorem}[equation]{Theorem}
\newtheorem{lemma}[equation]{Lemma}
\newtheorem{corollary}[equation]{Corollary}
\newtheorem{proposition}[equation]{Proposition}
\newcommand{\cubeind}{\mathfrak{c}}
\begin{document}

\begin{abstract}
We prove that the graph on $\mathbb F_q$ in which two elements are adjacent
when their difference is a nonzero cube has a complete proper coloring with
$(q+2)/3+\lfloor\sqrt q/(20\log q)\rfloor$ classes whenever $q=t^2$ for an
odd prime power $t\ge2541$ congruent to $2$ or $5$ modulo $9$.
This disproves Timmons' conjecture that $(q+2)/3$ is the achromatic number of
this graph for all large $q$. The colorings are built from the Frobenius
automorphism of $\mathbb F_q$ over $\mathbb F_t$, and a coloring with
$(q+5)/3$ classes exists already for every such $t\ge41$. We also show that the achromatic number is at most
$q/2-\sqrt q/12+1/2$ when $q=t^4$ for an odd prime power $t\equiv2\pmod 3$.
This paper was generated by AxiomProver, an internal harness for mathematical research and discovery under development by Axiom Math.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

For $k\ge2$ and a prime power $q\equiv1\pmod{2k}$, let $G_k(q)$ be the graph
on $\mathbb F_q$ in which two elements are adjacent when their difference is a
nonzero $k$th power. It is undirected because $-1$ is a $k$th power, and for
$k=2$ it is the Paley graph. A \emph{complete proper coloring} of a graph
partitions its vertices into independent sets, called classes, with an edge
between every two distinct classes. The largest number of classes in such a
coloring is the \emph{achromatic number} $\chi_a$. Timmons~\cite[Theorem~1.1]{T}
proved that $\chi_a(G_k(q))\ge(q-1)/k+1$ once $q$ is large in terms of
$k\ge3$, so that the achromatic number grows linearly in $q$, and he observed
that the correct coefficient of $q$ is unknown for every $k\ge3$. For the cubic
graph his bounds read $(q+2)/3\le\chi_a(G_3(q))\le(q-1)/2$~\cite[Theorem~1.4(b)]{T}, and he
conjectured~\cite[\S1, p.~4, after Theorem~1.4]{T} that the lower bound is
the exact value for all sufficiently large $q$. Our first result disproves
this conjecture by a margin that grows with $q$. Here and below $\log$ is the
natural logarithm.

\begin{theorem}\label{h:asymptotic}
Let $t$ be an odd prime power congruent to $2$ or $5$ modulo $9$, and let
$q=t^2$. If $t\ge2541$, then
\[
 \chi_a(G_3(q))\ge\frac{q+2}{3}+\left\lfloor\frac{\sqrt q}{20\log q}\right\rfloor.
\]
\end{theorem}

\begin{corollary}\label{h:infinitelymany}
For infinitely many prime powers $q\equiv1\pmod6$ we have
$\chi_a(G_3(q))>(q+2)/3$.
\end{corollary}

\begin{proof}
Take $t=5^{6j+1}$ with $j\ge1$ in Theorem~\ref{h:asymptotic}. Since
$5^6\equiv1\pmod9$, we have $t\equiv5\pmod9$.
\end{proof}

The colorings of Theorem~\ref{h:asymptotic} are attached to the subfield
$K=\mathbb F_t$. The congruence on $t$ makes every element of $K^*$ a cube,
while the conjugation $z\mapsto z^t$ interchanges the two nontrivial cosets of
the cubes. Almost every class has the form $\{x,ax,ax^t\}$, where $a$ is a primitive cube root of unity and $x$ lies in $H\cup a^2H$ for the group $H$ of nonzero cubes, and $(q-1)/3$ of the classes contain exactly one cube each. The cubes of $K^*$
are fixed by conjugation, and at each of them a free choice between two pairs
leaves one vertex of $aK^*\cup a^2K^*$ uncovered. These $t-1$ vertices and zero
form the remaining classes. We give each new class but one a single vertex of
$a^2K^*$ and distribute the uncovered vertices of $aK^*$ at random. The Weil
bound over $K$ shows that every cube and every vertex of $a^2K^*$ has at least about
$2t/9$ neighbors on $aK^*$ that are not adjacent to a given other vertex of
$a^2K^*$, and this makes
the coloring complete with positive probability for about $t/\log t$ new
classes. For smaller $t$ a careful choice of the uncovered vertices gives two
new classes.

\begin{theorem}\label{h:cubic}
Let $t\ge41$ be an odd prime power congruent to $2$ or $5$ modulo $9$, and let
$q=t^2$. Then $G_3(q)$ has a complete proper coloring with $(q+5)/3$ classes.
In this coloring any three fixed fractional linear bijections of
$\mathbb P^1(\mathbb F_q)$, evaluated at a common parameter, give at most
$6(t+1)$ triple classes.
\end{theorem}

The order $\sqrt q/\log q$ in Theorem~\ref{h:asymptotic} is the limit of this
construction. Theorem~\ref{th:many} shows that, for $t\ge2\cdot10^6$, every complete
proper coloring containing the $(q-1)/3$ Frobenius classes of
Section~\ref{sec:13b} has at most
$(q+2)/3+8(\log3)\sqrt q/\log q$ classes. Indeed, simultaneous prescriptions of
cubic character values show that a new class avoiding zero with fewer than
$(\log_3t)/4$ vertices has no edge to two of the triples.

Fourth powers $q=t^4$ with $t\equiv2\pmod3$ allow an improvement of the upper bound.

\begin{theorem}\label{h:fourth}\label{res:I3:1}
Let $q=t^4$, where $t$ is an odd prime power congruent to $2$ modulo $3$. Every
two distinct nonadjacent vertices of $G_3(q)$ have exactly $(q+\sqrt q-2)/9$
common neighbors, and
\[
 \chi_a(G_3(q))\le\frac q2-\frac{\sqrt q}{12}+\frac12.
\]
\end{theorem}

The common-neighbor count comes from the evaluation of a cubic Jacobi sum over
$\mathbb F_q$ as $-\sqrt q$, obtained by lifting from the subfield of order
$t^2$. The class bound then follows from a count of the edges between the pair
classes of a coloring, in which every comparison of two pairs has one, two,
three or four cross edges and the common-neighbor count controls the
configurations with a shared endpoint.

The colorings of Theorem~\ref{h:cubic} are described by the map
$x\mapsto ax^t$, whose degree grows with $q$ and whose derivative vanishes. Our
next result shows that a template of bounded degree whose entries have nonzero
derivatives accounts for only $O(\sqrt q)$ classes. A \emph{template} of length $h$ is a tuple of nonconstant
rational functions $T_1,\ldots,T_h$ over $\mathbb F_q$. It represents the
unordered set $\{T_1(x),\ldots,T_h(x)\}$ at each $x\in\mathbb P^1(\mathbb F_q)$
where the values are finite and distinct.

\begin{theorem}\label{h:templates}
Fix a template of length $h$ and degree at most $D$ in each entry.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item If $1\le h<k$, the template represents at most
$O_{k,h,D}(\sqrt q)$ members of any family of disjoint $h$-sets in
$G_k(q)$ with an edge between every two members.
\item If $h=k=3$ and all three formal derivatives are nonzero, it
represents at most $O_D(\sqrt q)$ triple classes of any complete proper
coloring of $G_3(q)$ with more than $(q+2)/3$ classes.
\end{enumerate}
\end{theorem}

The two parts are Theorems~\ref{th:9a} and~\ref{th:9b}.

The pair classes of a complete proper coloring form a \emph{linked matching},
that is, a family of disjoint pairs of vertices with an edge between every two
of its pairs. Linked matchings control the leading coefficient of the
achromatic number. Summing $3-|C|$ over the classes $C$ shows that a coloring
of $G_3(q)$ with more than $(q+2)/3$ classes has at most $(q+b)/3$ classes,
where $b$ is the number of its pair classes (Lemma~\ref{lem:over}). Together
with Timmons' lower bound, a proof that every linked matching in $G_3(q)$ has
$o(q)$ pairs would therefore give $\chi_a(G_3(q))=q/3+o(q)$. Large linked
matchings resemble random families of pairs in their cross edges.

\begin{proposition}\label{h:dichotomy}
Let $q\equiv1\pmod6$ and let $\mathcal P$ be a linked matching of $b$ pairs in
$G_3(q)$. All but $O(b\sqrt q+b^{3/2}q^{1/4})$ of the comparisons of two
distinct pairs of $\mathcal P$ have exactly one or exactly four cross edges.
As $b/\sqrt q\to\infty$, the proportions of comparisons with one and with four
cross edges tend to $8/9$ and $1/9$, respectively.
\end{proposition}

This is Proposition~\ref{res:I2:1}. Our last main result concerns arbitrary
matchings. Write
$\cubeind\coloneqq1_{(\mathbb F_q^*)^3}-1/3$ on all of $\mathbb F_q$,
including zero. For two ordered pairs $(x,z),(y,w)$ we compare the endpoints
along the path $x,y,z,w$.

\begin{proposition}\label{h:matching}
Let $q\equiv1\pmod6$ tend to infinity. Let $U\subset\mathbb F_q^2$ consist of
$b\ge\epsilon q$ ordered pairs with all $2b$ endpoints distinct, where
$\epsilon>0$ is fixed. Then
\[
 \limsup_{q\to\infty}\frac{1}{b^2}
 \sum_{(x,z),(y,w)\in U}\cubeind(x-y)\cubeind(z-y)\cubeind(z-w)\le\frac{2}{27}.
\]
If the normalized sum tends to $2/27$, the first projection of $U$ and
a suitable ordered sample of $O(\log q)$ pairs from $U$, with replacement,
determine the partners of all but $o(q)$ first endpoints.
\end{proposition}

Proposition~\ref{th:9c} proves this and gives a strict improvement of the
constant when a positive proportion of the matching lies on parametrized
curves over subfields of small total weighted degree. In
Section~\ref{sec:linked} we also show that a matching with an edge between any
two of its pairs has few repeated differences: its additive energy is
$O(b^2\sqrt q)$, and it has $O(D\sqrt q)$ pairs on any curve $z=R(x)^{p^r}$
with $\deg R\le D$ and $R'\ne0$ (Theorem~\ref{res:I4:5} and Lemma~\ref{res:I4:4}).

\subsection*{Method of proof}

The colorings of Theorem~\ref{h:asymptotic} combine the Frobenius triples
with a random partition of the uncovered vertices. A reserved vertex of
$a^2K^*$ in each new class lets the classes be joined to one another through
the line $aK$, and the union bound succeeds because each requirement has
$\gg t$ independent chances of probability $\gg\log t/t$. The matching upper
bound for such completions is a prescription argument: a cube $y\notin K$
whose differences from the vertices of a small class have suitable cubic
characters, which exists by the Weil bound, separates that class from the two
triples through $y$ and its conjugate.

The upper bounds rest on prescriptions of multiplicative character values,
and the method for counting them is developed in~\cite{AP}. This paper applies
it. To
show that a template represents few classes, we fix a target class $C$ and
prescribe the values of a character of order $k$ on the irreducible factors of $T_i(x)-v$ for
$v\in C$ so that no element of $\{T_1(x),\ldots,T_h(x)\}$ is adjacent to any
element of $C$. By completeness, a parameter that represents a class can
satisfy the prescription of at most one target, namely its own class. The
Weil bound shows that a random parameter satisfies about the expected number
of prescriptions, with a variance controlled by the overlaps between the root
sets of different targets, and so only $O(\sqrt q)$ parameters can satisfy at
most one. When $h<k$ a prescription exists for every target, because each
factor enters at most $h$ conditions and each condition forbids one value. For
$h=k=3$ some targets admit no prescription. Infeasibility forces the
unordered triple of values of the template to be constant on entire fibers of
each map, which places the symmetric functions of $T_1,T_2,T_3$ in each of the
fields $\mathbb F_q(T_i)$. Field theory then reduces the template to
fractional linear maps, which we treat directly.

For matchings we write the product of three centered cube indicators as the
constant $2/27$, plus a linear term that is small by a second-moment estimate,
minus a nonnegative count of forbidden configurations. Near equality therefore
means that forbidden configurations are rare, and this makes a short random
sample of pairs sufficient to identify most partners. On curves defined over a
subfield, the Weil bound for Dirichlet characters on polynomials over the
subfield, as stated by Keating and Rudnick~\cite{KR}, makes the score of a
typical pair small.

\subsection*{Relation to previous work}

Timmons~\cite{T} obtained the lower bound $(q-1)/k+1$ and upper bounds, and he
conjectured the exact value $(q+2)/3$ for the cubic graph.
Theorem~\ref{h:asymptotic} shows that this value is exceeded by
$\gg\sqrt q/\log q$ infinitely often, and Theorem~\ref{h:fourth} improves the upper bound $(q-1)/2$ by a term
of order $\sqrt q$ when $q=t^4$ with $t\equiv2\pmod3$. The counts of
compatible character patterns are proved in~\cite[\S3]{AP}, where they are
compared with earlier work on simultaneous character prescriptions. Our use of
them differs in that we bound the variance of the number of prescriptions
satisfied over families of targets whose root sets overlap. We
use the Weil bound in the form of Lidl and Niederreiter~\cite[Theorem~5.41]{LN}.

This paper was generated by AxiomProver, an internal harness for mathematical research and discovery under development by Axiom Math.

\subsection*{Conventions and organization}

Throughout, $F=\mathbb F_q$, and in the cubic setting $q\equiv1\pmod6$,
$H\coloneqq(F^*)^3$ and $\varkappa$ is a character of exact order three on
$F^*$, extended by zero. Section~\ref{sec:9} constructs the colorings of
Theorems~\ref{h:asymptotic} and~\ref{h:cubic} and bounds the completions of
the Frobenius classes. Section~\ref{sec:char} states the Weil bound and the
character-sum estimates taken from~\cite{AP}. Section~\ref{sec:templates} proves Theorem~\ref{h:templates},
beginning with fractional linear templates, and Section~\ref{sec:fourth} proves
Theorem~\ref{h:fourth}. Section~\ref{sec:linked} treats matchings with an edge
between every two pairs, and Section~\ref{sec:comparisons} proves
Proposition~\ref{h:matching}. Section~\ref{sec:open} describes the questions
that remain open.

\section{Frobenius colorings}\label{sec:9}

We construct the colorings of Theorems~\ref{h:asymptotic} and~\ref{h:cubic} and bound the number of classes in any completion of the Frobenius classes. The following statement contains Theorem~\ref{h:cubic} and describes the class sizes.

\begin{theorem}\label{th:13}
Let $t\ge41$ be an odd prime power with $t\equiv2,5\pmod9$, and put $q=t^2$. The graph $G_3(q)$ has a complete proper coloring with $(q+5)/3$ classes. There are $t-1$ pairs, $(q-1)/3-(t-1)$ triples, and two further classes of sizes $(t-1)/2$ and $(t+1)/2$.

For this coloring, any three fixed fractional linear bijections of $\mathbb P^1(\mathbb F_q)$, evaluated at a common parameter, give at most $6(t+1)$ distinct triple classes as the parameter varies.
\end{theorem}

Fix $t$ as in the theorem and write
\[
 K\coloneqq\mathbb F_t,\qquad F\coloneqq\mathbb F_{t^2},\qquad
 \bar z\coloneqq z^t,\qquad H\coloneqq(F^*)^3,\qquad d\coloneqq(t^2-1)/3.
\]
Then $q\equiv1\pmod6$, and the sign of a difference does not affect adjacency because $-1$ is a cube. We will give each cube its own class. Conjugate pairs of cubes account for triples, while the fixed cubes give two choices each for a class of size two. The vertices left over from these choices will form the additional classes.

\subsection{Cubic labels in the quadratic extension}\label{sec:13a}

Conjugation interchanges the two nontrivial cosets of $H$. To label them, take an element $a$ of order three in $F^*$. Indeed, $X^2+X+1$ has no root in $K$ because the characteristic is not three and $3\nmid t-1$. We may therefore realize $F$ as $K[X]/(X^2+X+1)$ with $a$ the image of $X$. Then $\bar a=a^2$, and the fixed field is precisely $K$ because $X^t-X$ already has $t$ roots in $K$.

The cube map on $F^*$ has kernel $\{1,a,a^2\}$, so $|H|=d$. As $9\nmid t^2-1$, there is no element of order nine and hence no cube root of $a$ in $F$. Cubing permutes $K^*$ because the kernel there is trivial. Thus for either choice of $a$ we have
\[
 F^*=H\sqcup aH\sqcup a^2H,\qquad K^*\subset H.
\]
Define $\ell(z)\in\mathbb Z/3\mathbb Z$ by $z\in a^{\ell(z)}H$ for $z\ne0$. Labels add under multiplication, so $\ell(\bar z)=t\ell(z)=-\ell(z)$. In particular,
\[
 \overline{1-a}=1-a^2=-a^{-1}(1-a)
\]
gives $-\ell(1-a)=-1+\ell(1-a)$, whence $\ell(1-a)=2$.

\subsection{Independent choices for the pairs}\label{sec:13b}

We construct $d$ disjoint independent classes with an edge between every two of them, leaving a prescribed choice of one vertex from each pair $\{ak,a^2k\}$ for $k\in K^*$. More precisely, for every $\Lambda\subseteq K^*$ we leave uncovered exactly the two independent sets
\[
 A\coloneqq a\Lambda,\qquad B\coloneqq\{0\}\cup a^2(K^*\setminus \Lambda).
\]
Each class will contain a unique element of $H$ and have the form
\[
 \Theta(x)\coloneqq\{x,ax,a\bar x\},\qquad x\in H\cup a^2H,
\]
where a repeated entry is counted only once.

Every such $\Theta(x)$ is independent. The difference $(1-a)x$ has label $2+\ell(x)\in\{2,1\}$. For $w=x-a\bar x$ we have $\bar w=-a^{-1}w$, so if $w\ne0$ the calculation for $1-a$ gives $\ell(w)=2$. Finally, if $z=x-\bar x\ne0$, then $\bar z=-z$ gives $-\ell(z)=\ell(z)$ and hence $\ell(z)=0$. The third difference $az$ therefore has label $1$. These computations cover all distinct entries of $\Theta(x)$.

For $x\ne x'$ put $h=x-x'$. The differences between corresponding entries in $\Theta(x)$ and $\Theta(x')$ have labels
\[
 \ell(h),\qquad 1+\ell(h),\qquad 1-\ell(h).
\]
If $\ell(h)$ is $0$, $2$ or $1$, respectively, the first, second or third difference is a nonzero cube. Thus there is always an edge, even if one or both classes have a repeated entry in the displayed parametrization.

For each $y\in H$ we have two possible classes with unique cube $y$,
\[
 \Theta(y)=\{y,ay,a\bar y\},\qquad \Theta(a^2y)=\{y,a^2y,a^2\bar y\},
\]
where the second formula uses $\overline{a^2}=a$. Conjugation permutes $H$. From each orbit $\{y,\bar y\}$ of size two, choose one representative $y$ and take $\Theta(y)$ and $\Theta(a^2\bar y)$. These two triples partition
\[
 \{y,\bar y\}\ \sqcup\ a\{y,\bar y\}\ \sqcup\ a^2\{y,\bar y\}.
\]
At a fixed point $k\in K^*$, take $\Theta(a^2k)=\{k,a^2k\}$ if $k\in\Lambda$ and $\Theta(k)=\{k,ak\}$ otherwise. This leaves $ak$ in the first case and $a^2k$ in the second.

The three cosets partition $F^*$, so the sets attached to different orbits are disjoint and exhaust $F^*$ apart from the indicated leftovers. The parameters are distinct because the selected classes have different unique cubes. Exactly $t-1$ classes are pairs, one for each fixed point, and all the others are triples. The uncovered sets $A$ and $B$ are independent because every nonzero difference in $aK$ has label $1$ and every nonzero difference in $a^2K$ has label $2$.

\subsection{Choosing the two extra classes}\label{sec:13c}

We choose $\Lambda$ of size $(t-1)/2$ so that every vertex of $H\cup a^2K^*$ has a neighbor in $a\Lambda$. Regard $F$ as the affine plane over $K$. The nonzero vectors of a direction, that is, a one-dimensional $K$-subspace, are either all cubes or all noncubes because $K^*\subset H$. There are $d/(t-1)=(t+1)/3$ cube directions, none of them $aK$.

Fix $v\in H\cup a^2K^*$. Then $v\notin aK$. Each line through $v$ in a cube direction meets $aK$ exactly once, since the two directions are complementary subspaces. These intersections are distinct because two different lines through $v$ meet only at $v$. They are precisely the neighbors of $v$ in $aK$. Omitting zero removes one neighbor if $v\in H$ and none otherwise. Consequently
\[
 S_v\coloneqq\{k\in K^*:v-ak\in H\},\qquad |S_v|\ge(t-2)/3.
\]

Choose $\Lambda$ uniformly among the subsets of size $n/2$ of the $n=t-1$ elements of $K^*$. For $s=|S_v|\le n/2$ the probability of missing $S_v$ is
\[
 \frac{\binom{n/2}{s}}{\binom ns}
 =\prod_{j=0}^{s-1}\frac{n/2-j}{n-j}\le 2^{-s},
\]
and for larger $s$ it is zero. The probability of missing at least one $S_v$ is therefore at most
\[
 (d+t-1)2^{-(t-2)/3}<t^2 2^{-(t-2)/3}<1.
\]
At $t=41$ the middle expression is $1681/8192$, and increasing $t$ by three multiplies it by $(1+3/t)^2/2<1$ for $t\ge41$. This proves the last inequality for all the required $t$, since $t\equiv2\pmod3$. For a deterministic choice, order $K^*$ arbitrarily and take the lexicographically first half-size subset meeting every $S_v$. The probability bound guarantees that this finite search succeeds.

\subsection{Completeness and fractional linear parametrizations}\label{sec:13d}

The two extra classes complete the coloring because each of the first $d$ classes contains a cube. We also bound how many of its triples can come from one fractional linear parametrization.

\begin{proof}[Proof of Theorem~\ref{th:13}]
Use the classes of Section~\ref{sec:13b} with $\Lambda$ chosen in Section~\ref{sec:13c}, and add $A$ and $B$. These sets partition $F$ into independent sets, and the first $d$ classes are pairwise joined by edges. The cube $y$ in each of them is adjacent both to $0\in B$ and to some element of $A$. Also $B$ contains a nonzero member of $a^2K^*$, which has a neighbor in $A$ by the same choice of $\Lambda$. This proves completeness. The extra classes have sizes $(t-1)/2$ and $(t+1)/2$, both greater than three. Thus the numbers of pairs and triples remain $t-1$ and $d-(t-1)$, respectively, and the total number of classes is
\[
 d+2=(q+5)/3>(q+2)/3=d+1.
\]

Fix fractional linear bijections $U_1,U_2,U_3$ of $\mathbb P^1(F)$. If their values at a common parameter form one of the triples $\Theta(x)$, some ordered pair $i\ne j$ gives $x$ and $ax^t$, in that order. Write
\[
 U_j\circ U_i^{-1}(\zeta)=\frac{g_1\zeta+g_2}{g_3\zeta+g_4}.
\]
Both outputs are finite, so $g_3x+g_4\ne0$ and
\[
 ag_3x^{t+1}+ag_4x^t-g_1x-g_2=0.
\]
This polynomial is nonzero because $t>1$ and $(g_3,g_4)\ne(0,0)$. For each ordered pair there are therefore at most $t+1$ possible $x$. Each determines the common parameter uniquely as $U_i^{-1}(x)$, even when that parameter is $\infty$. Summing over the six ordered pairs gives at most $6(t+1)$ distinct triples.
\end{proof}

\subsection{Many extra classes}\label{sec:13e}

We now take $\Lambda$ to be $K^*$ with $\mu$ elements removed, so that only $\mu$ vertices of $a^2K^*$ remain uncovered, and split the uncovered vertices into $\mu+1$ classes. Completeness rests on the following count of neighbors on the line $aK$.

\begin{lemma}\label{lem:joint}
Let $\mathfrak b\in a^2K^*$ and $v\in H\cup a^2K^*$ with $v\ne\mathfrak b$. Then
\[
 \#\{k\in K^*:v-ak\in H,\ \mathfrak b-ak\notin H\}\ge\frac{2t}{9}-2\sqrt t-1.
\]
\end{lemma}

\begin{proof}
Put $u\coloneqq a^{-1}v$ and $w\coloneqq a^{-1}\mathfrak b$, so that $v-ak=a(u-k)$ and $\mathfrak b-ak=a(w-k)$. Neither $u$ nor $w$ lies in $K$, because $aK^*\subset aH$ is disjoint from $H\cup a^2K^*$, and $u\ne w$.

Suppose first that $u\ne\bar w$. For $z\ne0$ the indicator of $z\in H$ is $(1+\varkappa(z)+\varkappa(z)^2)/3$, so for $k\in K$
\[
 1_H(v-ak)\bigl(1-1_H(\mathfrak b-ak)\bigr)=\frac19\bigl(1+\varkappa(v-ak)+\varkappa(v-ak)^2\bigr)\bigl(2-\varkappa(\mathfrak b-ak)-\varkappa(\mathfrak b-ak)^2\bigr).
\]
The constant term of the expansion is $2/9$. Since $\varkappa(-a)$ has modulus one, every other term is a constant times $\varkappa(W_{ij}(k))$, where
\[
 W_{ij}(T)\coloneqq(T-u)^i(T-w)^j,\qquad 0\le i,j\le2,\quad (i,j)\ne(0,0).
\]
The constant has modulus $2/9$ for the two terms with $j=0$ and modulus $1/9$ for the other six. Let $Q_u,Q_w\in K[T]$ be the minimal polynomials of $u$ and $w$ over $K$. They are quadratic because $u,w\notin K$, and distinct because $w\ne u$ and $w\ne\bar u$. Let $Q$ be the product of $Q_u$ if $i\ne0$ and $Q_w$ if $j\ne0$. On polynomials $G\in K[T]$ coprime to $Q$, the map $G\mapsto\varkappa(G(u))^i\varkappa(G(w))^j$ is a character modulo $Q$, and its value at $T-k$ is $\varkappa(W_{ij}(k))$ because $\varkappa(-1)=1$. It is nontrivial: if $i\ne0$, then by the Chinese remainder theorem $G(u)$ takes every value in $F^*=K(u)^*$ as $G$ ranges over the polynomials congruent to $1$ modulo $Q_w$, and $\varkappa^i$ is nontrivial; the case $j\ne0$ is the same. No $T-k$ with $k\in K$ shares a factor with $Q$. The Riemann hypothesis for Dirichlet $L$-functions over $K[T]$, in the form \cite[\S3.4, (3.33)]{KR} with $n=1$, where the von Mangoldt weight of $T-k$ is one, therefore gives
\[
 \Bigl|\sum_{k\in K}\varkappa(W_{ij}(k))\Bigr|\le(\deg Q-1)\sqrt t,
\]
which is $\sqrt t$ if $i=0$ or $j=0$ and $3\sqrt t$ otherwise. Summing the expansion over $K$, the error is at most
\[
 \Bigl(2\cdot\frac29+2\cdot\frac19+4\cdot\frac19\cdot3\Bigr)\sqrt t=2\sqrt t.
\]
Removing $k=0$ changes the count by at most one, which gives the asserted bound.

Suppose next that $u=\bar w$. Then $\overline{v-ak}=a^2(\bar u-k)=a^2(w-k)$, so that $\mathfrak b-ak=a^2\,\overline{v-ak}$. Whenever $v-ak\in H$, the element $\mathfrak b-ak$ therefore has label $2$. All $k\in S_v$ qualify, and $|S_v|\ge(t-2)/3\ge2t/9-2\sqrt t-1$ by Section~\ref{sec:13c}.
\end{proof}

\begin{theorem}\label{th:many}
Let $t$ be an odd prime power with $t\equiv2,5\pmod9$, put $q=t^2$ and $\mu\coloneqq\lfloor t/(40\log t)\rfloor$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item If $t\ge2541$, then the graph $G_3(q)$ has a complete proper coloring with $(q+2)/3+\mu$ classes. It consists of $d$ classes constructed in Section~\ref{sec:13b} and $\mu+1$ classes contained in $aK\cup a^2K$.
\item Suppose that $t\ge2\cdot10^6$. Fix $\Lambda\subseteq K^*$ and the $d$ classes constructed from it in Section~\ref{sec:13b}, with any choice of the representatives $y$. Every complete proper coloring of $G_3(q)$ containing these $d$ classes has at most $(q+2)/3+4(t-1)/\log_3t$ classes.
\end{enumerate}
\end{theorem}

Since $t=\sqrt q$, we have $\mu=\lfloor\sqrt q/(20\log q)\rfloor$, so part~(i) is Theorem~\ref{h:asymptotic}. Part~(ii) gives at most $(q+2)/3+8(\log3)\sqrt q/\log q$ classes.

\begin{proof}
For~(i), choose distinct $s_1,\ldots,s_\mu\in K^*$, put $\mathfrak b_i\coloneqq a^2s_i$, and apply Section~\ref{sec:13b} with $\Lambda\coloneqq K^*\setminus\{s_1,\ldots,s_\mu\}$. The uncovered vertices are $0$, the $\mathfrak b_i$, and $ak$ for $k\in\Lambda$. For $k\in\Lambda$ let $\Upsilon_k$ consist of $0$ and the indices $1\le i\le\mu$ for which $ak$ is not adjacent to $\mathfrak b_i$. Independently for each $k\in\Lambda$, choose $i_k\in\Upsilon_k$ uniformly at random, and put
\[
 \mathfrak C_0\coloneqq\{0\}\cup\{ak:i_k=0\},\qquad \mathfrak C_i\coloneqq\{\mathfrak b_i\}\cup\{ak:i_k=i\}\quad(1\le i\le\mu).
\]
These sets partition the uncovered vertices. They are independent, because every nonzero difference in $aK$ has label $1$ and $ak$ enters $\mathfrak C_i$ with $i\ge1$ only if it is not adjacent to $\mathfrak b_i$.

The $d$ classes of Section~\ref{sec:13b} are pairwise joined by edges, and each contains a cube, which is adjacent to $0\in\mathfrak C_0$. The coloring is therefore complete if the following events all occur:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item for $1\le i\le\mu$ and $y\in H$, some vertex of $\mathfrak C_i\cap aK^*$ is adjacent to $y$;
\item for $1\le i\le\mu$ and $1\le j\le\mu$ with $j\ne i$, some vertex of $\mathfrak C_i\cap aK^*$ is adjacent to $\mathfrak b_j$;
\item for $1\le j\le\mu$, some vertex of $\mathfrak C_0\cap aK^*$ is adjacent to $\mathfrak b_j$.
\end{enumerate}
Consider an event of type (a) or (b), with index $i$ and vertex $v\ne\mathfrak b_i$. By Lemma~\ref{lem:joint}, at least $2t/9-2\sqrt t-1-\mu\ge t/6$ elements $k\in\Lambda$ have $ak$ adjacent to $v$ and not to $\mathfrak b_i$. Indeed, $40\log t\ge313$, so $\mu\le t/313$, and $t(1/18-1/313)\ge2\sqrt t+1$ for $t\ge2541$. Each such $k$ has $i\in\Upsilon_k$ and $|\Upsilon_k|\le\mu+1$, so $i_k=i$ with probability at least $1/(\mu+1)$, independently in $k$. The event therefore fails with probability at most
\[
 \left(1-\frac1{\mu+1}\right)^{t/6}\le\exp\left(-\frac{t}{6(\mu+1)}\right).
\]
For an event of type (c), the vertex $\mathfrak b_j$ has $(t+1)/3$ neighbors in $aK^*$ by the direction count of Section~\ref{sec:13c}, at least $(t+1)/3-\mu\ge t/6$ of them in $a\Lambda$, and each enters $\mathfrak C_0$ with probability at least $1/(\mu+1)$. The same bound follows. There are $\mu(d+\mu)<t^3$ events. Since $\mu+1\le t/(40\log t)+1$ and $(11/20)t\ge18\log t$, we have $t/(6(\mu+1))\ge3\log t$, so some event fails with probability less than $t^{3}t^{-3}=1$. Some choice of the $i_k$ thus gives a complete proper coloring with $d+\mu+1=(q+2)/3+\mu$ classes.

For~(ii), the vertices outside the $d$ classes are $0$ and, for each $k\in K^*$, exactly one of $ak$ and $a^2k$. The remaining classes of the coloring partition these $t$ vertices. Let $C$ be one of them avoiding zero. Then $C=\{a^{j_k}k:k\in S\}$ for a set $S\subseteq K^*$ of size $s=|C|$ and exponents $j_k\in\{1,2\}$. Suppose that $s\le(\log_3t)/4$. The $1+3s$ elements $0$ and $a^jk$ with $k\in S$ and $j\in\mathbb Z/3\mathbb Z$ are distinct. By~\cite[Corollary~3.3]{AP} applied to the corresponding shifts, the number of $y\in F$ with
\begin{equation}\label{eq:many:1}
 \ell(y)=0,\qquad \ell(y-a^jk)=j\quad(k\in S,\ j\in\mathbb Z/3\mathbb Z)
\end{equation}
is at least
\[
 \frac{q}{3^{1+3s}}-(1+3s)(t+1)\ge\frac{t^{5/4}}3-\Bigl(1+\frac34\log_3t\Bigr)(t+1),
\]
which exceeds $t$. Indeed, after division by $t$ the difference of the two sides is
\[
 h(t)\coloneqq\frac{t^{1/4}}3-\Bigl(1+\frac34\log_3t\Bigr)\Bigl(1+\frac1t\Bigr)-1,
\]
whose derivative is at least $(t^{1/4}/12-3/(2\log3))/t>0$ for $t\ge10^5$, and $h(2\cdot10^6)>0.6$. Choose such a $y$ outside $K$. Then $y\in H$ and $\bar y\ne y$. Conjugation negates labels and $\overline{y-a^{-j}k}=\bar y-a^jk$, so $\bar y$ also satisfies~\eqref{eq:many:1}. For $z\in\{y,\bar y\}$ and $r\in\mathbb Z/3\mathbb Z$ it follows that
\[
 \ell(a^rz-a^jk)=r+\ell(z-a^{j-r}k)=j.
\]
Every vertex of $C$ has $j=j_k\ne0$, so no vertex of $C$ is adjacent to any of the six elements of $\{1,a,a^2\}\{y,\bar y\}$. By Section~\ref{sec:13b} these six elements form two of the $d$ classes, which contradicts completeness. Hence every remaining class other than the one containing zero has more than $(\log_3t)/4$ vertices. These classes are disjoint subsets of the $t-1$ nonzero uncovered vertices, so there are fewer than $4(t-1)/\log_3t$ of them, and the coloring has at most $d+1+4(t-1)/\log_3t$ classes.
\end{proof}

The colorings of Theorems~\ref{th:13} and~\ref{th:many} have only $t-1=O(\sqrt q)$ pair classes, and in the coloring of Theorem~\ref{th:13} a single fractional linear template supplies at most $6(t+1)=O(\sqrt q)$ of the triples. The map $x\mapsto ax^t$ that describes the triples has zero derivative and degree $t$, in accordance with Theorems~\ref{th:9a} and~\ref{th:9b}.

\section{Character sums}\label{sec:char}

We state the Weil bound, recall the counts from~\cite[\S3]{AP} that we use,
and bound the variance of the number of prescriptions satisfied by a
parameter.

\begin{theorem}[{\cite[Theorem~5.41]{LN}}]\label{th:weil}
Let $\psi$ be a multiplicative character of exact order $k>1$ on
$\mathbb F_q^*$, extended by zero. If $P\in\mathbb F_q[T]$ is not a scalar
times a $k$th power over $\overline{\mathbb F}_q$ and has $\nu$ distinct roots in
$\overline{\mathbb F}_q$, then
\[
 \Bigl|\sum_{x\in\mathbb F_q}\psi(P(x))\Bigr|\le(\nu-1)\sqrt q.
\]
\end{theorem}

A parameter is strict for a family of polynomials if it avoids all their roots.
Lemma~3.2 of~\cite{AP} determines which patterns of character values occur at
strict parameters and counts the parameters realizing each of them. By its
consequence~\cite[Corollary~3.3]{AP}, for $j$ distinct shifts $T-r$ and a
character $\psi$ of order $k>1$, the number of parameters at which $\psi(T-r)$
takes prescribed nonzero values is at least $q/k^j-j(\sqrt q+1)$ and is
$q/k^j+O_j(\sqrt q)$.

\subsection{Variance for overlapping prescriptions}\label{sec:variance}

We first retain the sign of each covariance, including those for lists that share a factor. A strict list assigns one nonzero character value to each of a set of distinct monic irreducibles. Two lists conflict if they assign different values to a common factor. The empty list has degree zero and density one, and every parameter satisfies it.

\begin{lemma}\label{th:8}
Fix an integer $k>1$ dividing $q-1$, a character of exact order $k$ on $F^*$ and an integer $D\ge0$. Let $U_0$ be the set of parameters realizing a base list, and let $1,\ldots,n$, with $n\ge1$, be further lists involving no base factor. Suppose each list, including the base, has total degree at most $D$.

For $0\le j\le n$ put $p_j\coloneqq k^{-s_j}$, where $s_j$ counts the factors of list $j$ and $j=0$ denotes the base. For $1\le i,j\le n$, including $i=j$, put $p_{ij}=0$ if the lists conflict and $p_{ij}=k^{-s_{ij}}$ otherwise, where $s_{ij}$ counts the distinct factors in their union. If every $x\in X\subset U_0$ realizes at most $u$ further lists and $\sum_{j=1}^n p_j>u\ge0$, then
\begin{equation}\label{eq:m:12}
 |X|\left(\sum_{j=1}^n p_j-u\right)^2
 \le q p_0\sum_{i,j=1}^n(p_{ij}-p_i p_j)+12D n^2(\sqrt q+1).
\end{equation}
In particular, if $k,D,u$ and the number of further lists containing any given factor are bounded, then there are constants $C_1,C_2$ depending only on these bounds such that
\[
 |X|>C_1\sqrt q\quad\Longrightarrow\quad n\le C_2q/|X|.
\]
\end{lemma}

\begin{proof}
Distinct monic irreducibles over $F$ have disjoint sets of simple geometric roots. At a root of any factor with nonzero frequency the multiplicity in the character product is therefore nonzero modulo $k$. By~\cite[Lemma~3.2]{AP}, the number of parameters satisfying the base and up to two compatible further lists differs from $q$ times the corresponding density by at most $3D(\sqrt q+1)$. For two conflicting lists the joint count is exactly zero.

Write $I_j$ for the indicator of list $j$. In the expansion of
\[
 \sum_{x\in U_0}\left(\sum_{j=1}^n(I_j(x)-p_j)\right)^2
\]
the contribution of each ordered pair has four terms. Their main terms sum to $qp_0(p_{ij}-p_i p_j)$, and the sum of the absolute errors is at most $12D(\sqrt q+1)$. On $X$ the inner sum is at most $u-\sum_j p_j<0$. Restricting the nonnegative outer sum to $X$ proves \eqref{eq:m:12}.

Disjoint lists have zero main covariance, and conflicting lists have negative main covariance. Each nonempty list has at most $D$ factors, so under the incidence bound only $O(n)$ ordered pairs can have positive main covariance. Empty lists contribute none. For $n\ge2(u+1)k^D$ we have $\sum_j p_j-u\ge n/(2k^D)$. If $|X|>C_1\sqrt q$ with $C_1$ sufficiently large, the error in \eqref{eq:m:12} is then at most half the lower bound $|X|n^2/(4k^{2D})$ for its left side. It follows that $|X|n^2\ll qn$. For smaller $n$ we increase $C_2$, using $|X|\le q$.
\end{proof}

The following special case of Lemma~\ref{th:8} is used for fractional linear templates.

\begin{corollary}\label{cor:forcing}
Let $q\equiv1\pmod6$ and fix a character of exact order three on $F^*$. Let $U_0$ be the set of parameters at which at most three distinct shifts $T-r$ take prescribed character values, and let $X\subset U_0$. Consider $n$ further lists, each prescribing values on at most nine distinct shifts outside the base, such that each shift occurs in at most three further lists and each $x\in X$ satisfies at most one further list. Then there are absolute constants $C_1,C_2$ such that $|X|>C_1\sqrt q$ implies $n\le C_2q/|X|$.
\end{corollary}

\begin{proof}
Apply Lemma~\ref{th:8} with $k=3$, $D=9$ and $u=1$. For $n>3^9$ the required strict inequality follows from $\sum_j p_j\ge n3^{-9}>1$. For $n\le3^9$ it suffices to take $C_2\ge3^9$.
\end{proof}

We will also use a bound with separate degree limits for the base and the further lists. Here we estimate all overlapping pairs trivially.

\begin{corollary}\label{th:8a}
For a character of exact order $k>1$ on $F^*$, let $D_0,D_1\ge0$ be integers and let $X$ be any subset of the cell $U_0$ defined by a strict base list of total degree at most $D_0$. Take $n\ge1$ further strict lists, each on distinct monic irreducibles outside the base and of total degree at most $D_1$. Suppose that each irreducible occurs in at most $\tau\ge1$ further lists and each $x\in X$ satisfies at most $u$ further lists. If $nk^{-D_1}>u\ge0$, then
\begin{equation}\label{eq:m:V}
 |X|(nk^{-D_1}-u)^2\le qn\bigl(1+D_1(\tau-1)\bigr)+4n^2(D_0+2D_1)(\sqrt q+1).
\end{equation}
Assignments within a list are single-valued, but different lists may conflict.
\end{corollary}

\begin{proof}
Let $I_j$ and $p_j=k^{-s_j}$ be as in the proof of Lemma~\ref{th:8}. For disjoint lists $i,j$ the four main terms in the sum of $(I_i-p_i)(I_j-p_j)$ over $U_0$ cancel. Indeed, apply~\cite[Lemma~3.2]{AP} to the base and its unions with either or both lists. Each error is at most $(D_0+2D_1)(\sqrt q+1)$ in absolute value. Counting the diagonal and, for each of at most $D_1$ factors per list, at most $\tau-1$ other lists gives at most $n(1+D_1(\tau-1))$ exceptional ordered pairs. Each contributes at most $q$ in absolute value, even in case of conflict. This bounds the sum of the square of $\sum_j(I_j-p_j)$ over the entire cell by the right side of \eqref{eq:m:V}. On $X$ the square is at least $(nk^{-D_1}-u)^2$ because $\sum_jp_j\ge nk^{-D_1}$.
\end{proof}

\section{Templates in complete colorings}\label{sec:templates}

We prove Theorem~\ref{h:templates}. Throughout, $k\ge2$ and $q\equiv1\pmod{2k}$. A rational template $T=(T_1,\ldots,T_h)$ represents the sets
\[
 \{T_1(x),\ldots,T_h(x)\},\qquad x\in\mathbb P^1(F),
\]
at parameters where the values are finite and distinct. When $h<k$ we can prescribe the character values of the irreducible factors one at a time, since each factor affects at most $h$ comparisons.

\subsection{Templates with fewer than \texorpdfstring{$k$}{k} entries}

\begin{theorem}\label{th:9a}
Suppose $k\ge2$, $q\equiv1\pmod{2k}$, $1\le h<k$ and $D\ge1$. Let $T_1,\ldots,T_h\in F(\zeta)$ be nonconstant rational functions of degrees at most $D$. In any family of disjoint $h$-sets in $G_k(q)$ with an edge between every two distinct sets, at most $O_{k,h,D}(\sqrt q)$ distinct sets are represented by this template. In particular the bound holds for the $h$-element classes of any complete proper coloring.
\end{theorem}

\begin{proof}
Let $N$ count the represented sets and assume $N\ge2$. Choose one parameter for each set, omitting at most one representative at infinity. To allow inseparable maps, write $p=\operatorname{char}F$ and
\[
 T_i=(A_i/B_i)^{p^{j_i}},\qquad \gcd(A_i,B_i)=1,\qquad A_i'B_i-A_iB_i'\ne0.
\]
Indeed, if the derivative numerator of a reduced fraction vanishes, each polynomial divides its own derivative, so both derivatives vanish. Both polynomials are then $p$th powers by perfectness of $F$. Extracting $p$th roots decreases the degree, so repetition gives the asserted nonconstant separable fraction. All degrees are at most $D$.

Fix a character of order $k$ and write it as $z\mapsto\exp(2\pi\mathrm{i}\ell(z)/k)$, with $\ell:F^*\to\mathbb Z/k\mathbb Z$. Partition the finite representatives by the labels $\ell(P(x))$ for the distinct monic irreducibles dividing $\prod_i B_i$. These values are defined since each representative gives finite outputs. The total base degree $D_0$ is at most $hD$, so a largest part $X$ satisfies
\[
 |X|\ge (N-1)/k^{hD}.
\]
On its base cell every $\ell(B_i(x))$ is fixed, including the contribution of the leading coefficient.

We take the $N$ represented sets themselves as targets $C$. For each $i$ discard a target if it contains a finite value of $T_i$ at infinity, at a geometric root of any $B_l$, or at a geometric root of $A_i'B_i-A_i B_i'$. There are at most $1+hD+2D$ such points for each $i$, and each finite value belongs to at most one target by disjointness. Thus at most $h(1+hD+2D)$ targets are discarded.

For $v$ in a remaining target let $v_i\in F$ be the unique $p^{j_i}$th root of $v$. The polynomial
\[
 P_{iv}\coloneqq A_i-v_i B_i
\]
has degree $\max(\deg A_i,\deg B_i)>0$, since a degree drop would give the excluded value at infinity. Its roots avoid every denominator root by coprimality and the exclusions. A multiple root would annul $A_i'B_i-A_iB_i'$, also excluded. Its monic irreducible factors are therefore distinct and outside the base.

To rule out an edge from $T_i(x)$ to $v$ it suffices to prescribe strict labels on these factors satisfying
\begin{equation}\label{eq:m:C}
 \ell(\operatorname{lc}P_{iv})+\sum_{P\mid P_{iv}}\ell(P(x))-\ell(B_i(x))\ne0\pmod k,
\end{equation}
where the sum runs over monic irreducibles. Indeed, $T_i(x)-v=(P_{iv}(x)/B_i(x))^{p^{j_i}}$, and multiplication by $p^{j_i}$ is invertible modulo $k$. For a fixed $i$ the polynomials for distinct $v$ are coprime, since a common root would annul $B_i$ by subtraction and hence also $A_i$. Each factor thus occurs in at most $h$ conditions \eqref{eq:m:C} across all targets.

For each target order the factors arbitrarily and assign their labels in that order. Whenever the current factor is the last unassigned one in a condition, exactly one label is forbidden, since its coefficient is one. At most $h<k$ labels are forbidden in total. We obtain a strict list for every remaining target, with total degree at most $D_1=h^2D$ per list and incidence at most $h$ per factor.

Any representative in $X$ satisfying a target list has no edge to that target, so the target must be its own set. Let $n$ be the number of retained targets. If $n<2k^{D_1}$, the discard bound already gives the conclusion. Otherwise $nk^{-D_1}-1\ge nk^{-D_1}/2$, and \eqref{eq:m:V} with $u=1$ and $\tau=h$ gives
\[
 |X|\le 4k^{2D_1}\left((1+D_1(h-1))q/n+4(hD+2D_1)(\sqrt q+1)\right).
\]
For $n\le\sqrt q$ we again use the discard bound. For $n>\sqrt q$ the displayed estimate and $N\le1+k^{hD}|X|$ give $N=O_{k,h,D}(\sqrt q)$.
\end{proof}

\subsection{Overcolorings of the cubic graph}\label{sec:over}

From now on $q\equiv1\pmod6$ and $H=(F^*)^3$. We call a complete proper
coloring of $G_3(q)$ with more than $(q+2)/3$ classes an
\emph{overcoloring}, and we write $d\coloneqq(q-1)/3$ for the common degree of
the vertices.

\begin{lemma}\label{lem:over}
An overcoloring of $G_3(q)$ with $m$ classes has no singleton class. If $b$
counts its classes of size two, then
\begin{equation}\label{eq:I1:3}
b=3m-q+\sum_{|C|\ge4}(|C|-3)\ge 5+\sum_{|C|\ge4}(|C|-3),
\end{equation}
where the sums run over the classes $C$ of size at least four. In particular,
the classes of size at least four contain at most $4b$ vertices.
\end{lemma}

\begin{proof}
A singleton would need a neighbor in each of the other $m-1>d$ classes,
whereas its degree is $d$. The identity follows by summing $3-|C|$ over the
classes. Since $m>d+1$ and $q\equiv1\pmod3$, we have $m\ge(q+5)/3$, which gives
the inequality. Finally $|C|\le4(|C|-3)$ for $|C|\ge4$.
\end{proof}

\subsection{Fractional linear templates}\label{aux:I1}

We first show that few classes arise from the same two or three
fractional linear maps. The character conditions are imposed at a common
parameter, so coincidences among the roots must be counted before applying a
character estimate.

\begin{theorem}\label{res:I1:1}
Let $T_i$ be fractional linear bijections of $\mathbb P^1(F)$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item In any complete proper coloring of $G_3(q)$, at most $O(\sqrt q)$
classes have the form $\{T_1(r),T_2(r)\}$ with two distinct finite entries.
\item In any overcoloring, at most $O(\sqrt q)$ classes have the form
$\{T_1(r),T_2(r),T_3(r)\}$ with three distinct finite entries.
\end{enumerate}
In both cases the parameter $r\in\mathbb P^1(F)$ is common to the entries
of a class. The constants are absolute, and the maps may vary with the
field and the coloring.
\end{theorem}

\begin{proof}
Write $\ell:F^*\to\mathbb Z/3$ for the exponent of $\varkappa$, so that $\varkappa(z)=\exp(2\pi\mathrm i\ell(z)/3)$, and write $T(r)=\{T_i(r)\}$ for the template image. We give the argument with $h=3$ maps, or $h=2$ for the last assertion. Equal maps cannot produce classes of size $h$. Choose one parameter per distinct class of the template, discarding $r=\infty$ (at most one). Write
\[
T_i(x)=\frac{a_i x+b_i}{c_i x+e_i},\quad Q_i(x)=c_i x+e_i,\quad \Delta_i=a_i e_i-b_i c_i\ne0,
 \qquad p_i=T_i^{-1}(\infty).
\]

All chosen parameters avoid the finite poles. Split them by the at most $3^h$ choices of the vector $L_i=\ell(Q_i(x))$. Take a largest part $X$. The labels of $x-p$ for all distinct finite poles $p$ are fixed on $X$, as required in Corollary~\ref{cor:forcing}. Constant denominators impose no condition. We may suppose $|X|>C_1\sqrt q$, since otherwise we are done, and we may increase the absolute constant $C_1$ of Corollary~\ref{cor:forcing} throughout.

Consider any class $C$ of size two or three. Exclude from consideration classes containing any finite $T_i(p_j)$ or $T_i(\infty)$; their number is $O(1)$ by disjointness. For $v\in C$ put $r=T_i^{-1}(v)$, now finite and not a pole of any map. For $x\in X$ and $x\ne r$ the edge from $T_i(x)$ to $v$ occurs exactly when
\begin{equation}\label{eq:I1:5}
\ell(x-r)= -\ell(\Delta_i)+L_i+\ell(Q_i(r)),
\end{equation}
by the difference formula for $T_i$. At each root there is at most one restriction per $i$. Call $C$ forced if at some root all three labels occur on the right in~\eqref{eq:I1:5} among restrictions at that root. Otherwise choose one unused label at each root. These at most $3h$ prescriptions ensure no edge from $T(x)$ to $C$, so by completeness can hold only if $T(x)=C$. A root belongs to the lists of at most $h$ classes, since those classes must contain some $T_i(r)$. Thus by Corollary~\ref{cor:forcing} there are $O(\sqrt q)$ unforced classes of size two or three. For $h=2$ no class can be forced, proving the pair assertion by applying this to the original template pairs.

For $h=3$, forcing implies that $C$ contains $T(r)$ for a root $r$ exhibiting all three labels. At most six finite nonpole parameters have any equality $T_i(r)=T_j(r)$, since two distinct fractional linear maps agree at at most two points by cross multiplication. Each such $r$ can force at most one class. Therefore the number $b$ of pair classes is $O(\sqrt q)$, and, by Lemma~\ref{lem:over}, all but $O(\sqrt q)$ vertices are in triples of the original template. This includes the large classes, whose total size is at most $4b$.

We next determine the pole labels for almost all parameters. Use one finite parameter per template triple retained after the preceding discard, not requiring a finite representative for a class represented only at infinity. A type $L$ means its denominator vector as above. Call it large if there are more than $C_1\sqrt q$ such parameters. For any two large types $L,M$ (possibly the same),
\begin{equation}\label{eq:I1:6}
\big(-\ell(\Delta_i)+L_i+M_i\big)_{i=1}^3 \text{ has three distinct entries}.
\end{equation}

Indeed, for a fixed parameter $r$ of type $M$, the three same-coordinate restrictions in~\eqref{eq:I1:5} have that common root $r$. The other six roots $T_i^{-1}T_j(r)$, $i\ne j$, are different from $r$ by distinctness of the triple. If some other root $r_*$ carries all three restrictions, then $T(r_*)\subseteq T(r)$. Excluding coincidences within $T(r_*)$ as in the initial choice of parameters, this could happen through a permutation of the coordinates. We must allow for this symmetry; the following argument removes it.

Let $\Gamma$ be the group of fractional linear maps $U$ such that $T_i U=T_{\pi(i)}$ for some permutation $\pi$. Each $U$ determines a unique $\pi$, and $U$ is determined by the image of index 1, so $|\Gamma|\le3$. The set $\Gamma$ is a group, since $T_iUU'=T_{\pi'\pi(i)}$ when $U'$ induces $\pi'$. Any nonidentity $U$ has no fixed index, since $T_i$ is invertible, so it induces a $3$-cycle and $|\Gamma|\in\{1,3\}$. For a fixed permutation, $r_*=T_1^{-1}T_{\pi(1)}(r)$, and if the identities for the other two indices are not both identities of maps, there are at most two such $r$. Thus outside $O(1)$ triples, all alternative full roots are exactly $U(r)$ with $U\in\Gamma$. If $\Gamma$ is nontrivial, it has order three, permutes the maps cyclically, and after replacing $x$ by $T_1(x)$ the template consists of the orbits of a projective transformation $V$ of order three: $\{x,V(x),V^2(x)\}$. Distinct orbits are disjoint. Since all but $O(\sqrt q)$ vertices lie in independent template triples, $x-V(x)$ must be a noncube for all but $O(\sqrt q)$ finite $x$ away from poles and fixed points. This is impossible: if $V$ is affine, it has slope different from $1$ (a nonidentity translation has order the characteristic, which is not three), so $x-V(x)$ is nonconstant linear. If $V$ is nonaffine, $x-V(x)=G(x)/Q(x)$ with $G$ quadratic and $Q$ linear coprime. Away from the pole, $G/Q$ and $GQ^2$ differ by a cube factor. The polynomial $GQ^2$ has a root of multiplicity two at the pole because $G$ and $Q$ are coprime.

In the affine case the linear polynomial has a simple root. Thus in either case the polynomial has at most three distinct geometric roots and at least one root of multiplicity prime to three. Theorem~\ref{th:weil} applies to both $\varkappa$ and $\varkappa^2$. Each sum has modulus at most $2\sqrt q$ before we omit the poles and zeros, whose removal changes the sum by $O(1)$. On the remaining arguments the cube indicator is $(1+\varkappa+\varkappa^2)/3$. We obtain $q/3+O(\sqrt q)$ values of $x$ for which $x$ and $V(x)$ are adjacent, contradicting independence for large $q$.

We are left with trivial $\Gamma$. If \eqref{eq:I1:6} failed, all but $O(1)$ triples of type $M$ would be unforced relative to the parameters of type $L$ by the preceding root analysis. By Corollary~\ref{cor:forcing}, the type-$M$ triples then number at most $O(1)+C_2q/|X_L|<O(1)+(C_2/C_1)\sqrt q$, where $X_L$ is the type-$L$ set. Once $C_1^2>C_2$ and $q$ is large, this is less than $C_1\sqrt q$, contradicting largeness of type $M$. This proves~\eqref{eq:I1:6}.

For large types $L,M$, the two vectors $\phi_i=-\ell(\Delta_i)+2L_i$ and $\phi'_i=-\ell(\Delta_i)+2M_i$ are permutations of $\mathbb Z/3$, and $\phi+\phi'$ is a permutation by~\eqref{eq:I1:6}. Every permutation of $\mathbb Z/3$ has the form $u\mapsto\pm u+c_0$ (the six such maps are distinct). Thus $\phi'_i=\phi_i+c_0$ for all $i$, since the minus sign makes the sum constant. Consequently $L_i-L_j$ is independent of the large type. Discarding small types costs only $O(\sqrt q)$ vertices. Call parameters in the retained large types good. All but $O(\sqrt q)$ vertices occur in good triples.

We first treat the case of distinct poles. For $p_i\ne p_j$, let $s_{ij}=T_i(p_j)$, a finite vertex. If $y=T_i(x)$ for a good parameter, then
\begin{equation}\label{eq:I1:7}
\ell(y-s_{ij})=k_{ij}
\end{equation}
for a constant independent of the good type: $T_i(x)-s_{ij}$ is a nonzero constant times $Q_j(x)/Q_i(x)$, also when $p_j=\infty$, by their identical zero and pole on the projective line. We can therefore apply the preceding determination of the pole labels.

Suppose the poles are not all equal. Each $i$ then has at least one constraint \eqref{eq:I1:7}. If one can select one constraint for each $i$ without all three selected roots being identical, prescribe a different label from each selected $k_{ij}$ at its root. This is possible since at most two labels are forbidden per root. \cite[Corollary~3.3]{AP} gives $\gg q$ vertices in no good triple, impossible. Thus every available root equals a single $s$ (vary one selection at a time). Three distinct poles are impossible by injectivity of $T_i$. After reindexing $p_1=p_2\ne p_3$. Write $k_i$ for the unique constraint label for orientation $i$; if these are not all distinct, a missing label at $s$ gives the same contradiction. So every good triple uses each of the three cosets relative to $s$ once.

Change the parameter by a fractional linear bijection sending $p_1$ to $\infty$ and $p_3$ to $0$. In this coordinate $u$, the three maps are
\[
s+\vartheta_1u,\qquad s+\vartheta_2u,\qquad s+\vartheta_3/u
\]
with $\vartheta_1,\vartheta_2,\vartheta_3\ne0$, by their pole and value at the other pole. Good parameters have one fixed $\ell(u)$ by~\eqref{eq:I1:7}. Every $y$ of label $k_1$ at $s$ covered by a good triple must occur as the first coordinate, so all but $O(\sqrt q)$ parameters in that coset of $u$ must be good. However $\vartheta_1u-\vartheta_3/u$ is a nonzero cube at $q/9+O(\sqrt q)$ parameters in that coset. To check this count, off $u=0$ and $\vartheta_1u^2=\vartheta_3$, expand both order-three indicators. The nonconstant terms are constant multiples of character sums on $u^e(\vartheta_1u^2-\vartheta_3)^f$, $0\le e,f<3$, not both zero (reduce the exponent of $u$ modulo three). For $f>0$ the two distinct nonzero geometric roots of $\vartheta_1u^2-\vartheta_3$ have multiplicity $f$, since the characteristic is odd. For $f=0$ the root $0$ has multiplicity $e>0$. Thus each polynomial has at most three distinct geometric roots and a root of multiplicity prime to three. By Theorem~\ref{th:weil}, each nonconstant term contributes $O(\sqrt q)$, and omitting the excluded points changes the sum by $O(1)$. The constant term contributes $q/9+O(1)$, giving the asserted count and contradicting independence.

It remains to consider a common pole. Change parameters to send the common pole to infinity. The maps are now $\vartheta_i u+\vartheta'_i$ with nonzero slopes. The $\ell(\vartheta_i)$ are distinct: in the original coordinates the common denominator can be normalized to the same $Q$ for all maps, and \eqref{eq:I1:6} for a large type with itself gives distinct determinant labels (rescaling each matrix leaves \eqref{eq:I1:6} unchanged). The change of parameter multiplies all determinants by the same scalar, and the new common constant denominator can be normalized to $1$.

For each $i\ne j$ let $s_{ij}=s_{ji}$ be the common output of the two lines at their unique intersection parameter. If the lines are not concurrent, the three values $s_{12},s_{23},s_{31}$ are distinct, since equality for two pairs would give the same input by injectivity of their shared line. For $y=\vartheta_i u+\vartheta'_i$ the difference to coordinate $j$ is $(1-\vartheta_j/\vartheta_i)(y-s_{ij})$. For $(i,j)=(1,2),(2,3),(3,1)$ prescribe a label at $s_{ij}$ making this a cube. By~\cite[Corollary~3.3]{AP}, $\gg q$ vertices then cannot occur in an independent template triple, impossible.

In the concurrent case translate the parameter so the maps are $s+\vartheta_i u$ for a single center $s$. By Lemma~\ref{lem:over} choose a pair class $C_0$ avoiding $s$. For each orientation $i$, coordinate $j$ and $v\in C_0$, the root in $y$ of $s+(\vartheta_j/\vartheta_i)(y-s)-v$ is $r=s+(\vartheta_i/\vartheta_j)(v-s)\ne s$. For each root $r$ and each $v\in C_0$ producing it, the multiplier $\vartheta_j/\vartheta_i=(v-s)/(r-s)$ is uniquely determined. Thus \emph{at most two labels} of $y-r$ are forbidden by the requirement that every indicated difference be a noncube. Choose any remaining label independently at each of the at most eighteen roots. \cite[Corollary~3.3]{AP} gives $\gg q$ vertices which in every orientation give a triple having no edge to $C_0$. Completeness excludes them from all template triples, contradicting the coverage established by the root count. This proves the theorem for sufficiently large $q$; the bounded remaining range is absorbed by the absolute constant.
\end{proof}

\subsection{Triple classes in the cubic graph}

For $h=k=3$ three conditions on the last unassigned factor can forbid all three labels. We show that if too many targets admit no assignment, the unordered triple of map values is constant on many entire geometric fibers of each map. We can then express its elementary symmetric functions rationally in any one of the three coordinates.

\begin{theorem}\label{th:9b}
Let $q\equiv1\pmod6$, $k=h=3$ and $D\ge1$. Let $T_1,T_2,T_3$ be nonconstant rational functions over $F$ of degrees at most $D$ with nonzero formal derivatives. In any overcoloring of $G_3(q)$, at most $O_D(\sqrt q)$ triple classes are represented by their common-parameter template. The implied constant is uniform in the maps and the field.
\end{theorem}

\begin{proof}
We may assume that the three functions are pairwise distinct, since otherwise the template represents no triples. Write $T_i=P_i/Q_i$ in lowest terms, with $d_i\coloneqq\max(\deg P_i,\deg Q_i)$. Choose one representative parameter for each represented triple class and omit at most one at infinity. Partition the finite representatives by the character values on the distinct monic irreducible factors of $\prod_i Q_i$. There are at most $k^{hD}$ parts. On a largest part $X$ all denominators have fixed nonzero character. If $|X|\le C_1\sqrt q$, the result follows, so assume $|X|>C_1\sqrt q$ with $C_1$ the constant of Lemma~\ref{th:8} for the degree bound $9D$.

We now take as targets $C$ \emph{all} classes of size two or three, whether or not the template represents them. Discard a target containing a value $v$ for which some $P_i-vQ_i$ has degree less than $d_i$ or has a multiple root. Also discard it if any geometric root of such a polynomial is a pole of any map or a point where two maps agree. There is at most one value giving a degree drop for each $i$. By coprimality, a multiple root must annul the nonzero polynomial $P_i'Q_i-P_iQ_i'$. The poles and coincidences also number $O_D(1)$, since the maps are distinct and of bounded degree. Each exceptional point has at most one finite image per map, and the classes are disjoint. We have therefore discarded only $O_{k,D}(1)$ targets, even counting nonrational roots.

For a remaining target $C$ introduce one variable in $\mathbb Z/k\mathbb Z$ for the character exponent of each distinct monic irreducible factor of the polynomials $P_i-vQ_i$, $v\in C$. None is a denominator factor. For each $i,v$ impose the condition that the sum of the variables for $P_i-vQ_i$ avoid the single residue determined by its leading coefficient and the fixed denominator character, as in \eqref{eq:m:C}. We call this condition a clause of type $i$. Each clause is nonempty, and squarefreeness gives every variable coefficient one, irrespective of the degree of the factor. A variable occurs at most once for each $i$ because a common root for two different $v$ would annul both $P_i$ and $Q_i$.

Call $C$ feasible if these clauses have a simultaneous solution. For each feasible $C$ choose one solution as a further strict list. Its total degree is at most $h|C|D\le9D$. A factor belongs to the lists of at most $h$ targets, since at a geometric root each $T_i$ has just one value and the targets are disjoint. Any $x\in X$ satisfying a list represents a class with no edge to the corresponding target. By completeness that class must be the target itself, so $x$ satisfies at most one list. Lemma~\ref{th:8} with $u=1$ and degree bound $9D$ gives at most $O_{k,D}(q/|X|)=O_{k,D}(\sqrt q)$ feasible targets, with the same conclusion trivially if there are none.

To understand an infeasible target, repeatedly remove a variable occurring in fewer than three remaining clauses, together with all clauses containing it. Isolated variables can be assigned arbitrarily. If no clause remains, restore the variables in reverse order. At each restoration all other variables of the clauses removed with that variable are already assigned, having been removed later or never removed, so at most two labels are forbidden. This would give a solution.

If clauses remain, every remaining variable occurs in exactly three of them, one of each type. No remaining clause has lost any of its original factors, since removal of a factor would have removed the clause as well. At every geometric root $s$ of any remaining clause, the factor vanishing at $s$ thus occurs for all three maps, whence
\begin{equation}\label{eq:m:13}
 \{T_1(s),T_2(s),T_3(s)\}\subseteq C.
\end{equation}
The three values are finite and distinct by the exclusions. Every pair is therefore feasible, and in every infeasible triple we have equality in \eqref{eq:m:13}. Moreover, for each $i$ there is a $v\in C$ for which this equality holds at \emph{every} point of $T_i^{-1}(v)$. Indeed, take any remaining clause of type $i$. Its polynomial has $d_i$ distinct geometric roots, and each satisfies \eqref{eq:m:13}.

We next show that all but $O_D(\sqrt q)$ vertices lie in triples with this property. Every pair class outside the discarded targets is feasible, so the number $b$ of pair classes is $O_D(\sqrt q)$. By Lemma~\ref{lem:over}, the classes of size at least four contain at most $4b$ vertices. The discarded and feasible triples account for only another $O_D(\sqrt q)$ vertices. Thus the asserted property holds outside $O_D(\sqrt q)$ vertices. We may assume from now on that $q$ is sufficiently large in terms of $D$, absorbing the bounded remaining range in the implied constant.

Let $S_1,S_2,S_3$ be the elementary symmetric functions of the three maps in $F(\zeta)$, and set $\mathbb L\coloneqq F(S_1,S_2,S_3)$. We claim that
\begin{equation}\label{eq:m:14}
 \mathbb L\subset F(T_i)\qquad\text{for each }i.
\end{equation}
Fix $i$ and write any one of the symmetric functions as $S=A/B$ with $B=\prod_j Q_j$ and $\deg A\le3D$. For each of the infeasible triples just considered, choose a value $v$ for this $i$ whose entire fiber gives the triple. These values are distinct by disjointness of the triples, so there are $\gg q$ of them. On each such fiber $B$ is nonzero and $A$ is a single scalar multiple of $B$ because $S$ depends only on the unordered triple.

Reduce $A$ and $B$ modulo $P_i(\zeta)-YQ_i(\zeta)$ in $F(Y)[\zeta]$. The coefficient vectors of the two remainders have bounded rational degree in $Y$. In detail, the divisor has coefficients affine in $Y$ and leading coefficient $c(Y)\ne0$ in degree $d_i$. At each division step we can multiply the current polynomial by $c(Y)$ and subtract its former top coefficient times a shifted copy of the divisor. This increases the degree in $Y$ by at most one. There are at most $3D+1$ steps, so after multiplication of both remainders by $c(Y)^{3D+1}$ all entries are polynomials of degree at most $3D+1$.

At each chosen $v$ we have $c(v)\ne0$, because degree drops were discarded. The specialized remainders are proportional, since their corresponding linear combination has degree less than $d_i$ and vanishes at all $d_i$ roots. The remainder of $B$ is nonzero there and hence also over $F(Y)$. Each two-by-two minor of the cleared coefficient vectors vanishes at $\gg q$ values and has degree at most $2(3D+1)$, so all minors vanish identically. Taking a ratio at a nonzero coordinate of the second vector gives $\Xi\in F(Y)$ of bounded degree such that
\[
 A\equiv \Xi(Y)B\pmod{P_i(\zeta)-YQ_i(\zeta)}.
\]
The nonconstant rational function $T_i(\zeta)$ is transcendental over $F$, since it takes infinitely many values over the algebraic closure by the finite bound on its fiber sizes. We can thus substitute $Y=T_i(\zeta)$ in the division identity without annihilating a nonzero denominator in $F[Y]$. The divisor becomes zero, giving $S=\Xi(T_i)$ and proving \eqref{eq:m:14} with bounded-degree expressions.

We distinguish the possible factorizations over $\mathbb L$ of the polynomial
\[
 \Pi(Z)\coloneqq Z^3-S_1Z^2+S_2Z-S_3,
\]
whose distinct roots are $T_1,T_2,T_3$. We use the degree formula $[F(y):F(R(y))]=\deg R$ for a nonconstant rational function of an indeterminate $y$. To see it, write $R=A_0/B_0$ in lowest terms. The polynomial $A_0(Z)-YB_0(Z)$ is irreducible in $F[Z,Y]$, since it is linear in $Y$ and any factor independent of $Y$ would divide both $A_0$ and $B_0$. It remains irreducible over $F(Y)$ by clearing denominators and removing common factors of coefficients. Indeed a product of primitive polynomials is primitive, as one sees by reduction modulo each irreducible of $F[Y]$. Now substitute $Y=R(y)$ to get the minimal polynomial of $y$ up to a scalar. Its degree in $Z$ is $\deg R$. In particular two generators of the same rational function field over $F$ differ by a fractional linear transformation.

Suppose first that $\Pi$ splits over $\mathbb L$. Then $\mathbb L=F(T_i)$ for every $i$ by \eqref{eq:m:14}. In the parameter $T_1$ all three maps are fractional linear bijections over $F$. Every triple originally represented is therefore represented by this fractional linear template, so Theorem~\ref{res:I1:1}(ii) applies.

Suppose next that $\Pi$ is irreducible over $\mathbb L$. For each $a$ write $S_a=\Xi_a(T_1)$ as in \eqref{eq:m:14}. The $\mathbb L$-isomorphism $\mathbb L(T_1)\to \mathbb L(T_i)$ sending $T_1$ to $T_i$ fixes $S_a$, so the \emph{same} function $\Xi_a$ gives $S_a=\Xi_a(T_i)$ for every $i$. Substituting $\Xi_a(Y)$ for $S_a$ in $\Pi$ gives a polynomial divisible by $Z-Y$, since evaluation at $Z=Y$ vanishes after the transcendental substitution $Y=T_1$. Let $\delta(Y)$ be the discriminant of the remaining monic quadratic. It has bounded rational degree and is nonzero because the original roots are distinct.

For any vertex $v$ of a triple satisfying equality in \eqref{eq:m:13}, choose a point $s$ giving that triple and a coordinate with $T_i(s)=v$. Away from the bounded set of poles of the rational coefficients, evaluation of $S_a=\Xi_a(T_i)$ at $s$ shows that the quadratic at $v$ has the other two members of the triple as roots. Thus $\delta(v)$ is square for all but $O_D(\sqrt q)$ values of $v$.

In fact $\delta$ is a square in $F(Y)$. Otherwise, writing $\delta=\delta_1/\delta_2$ in lowest terms, the polynomial $\delta_1\delta_2$ is either a nonsquare constant times a square or has a geometric root of odd multiplicity. In the first case every value away from zeros and poles is nonsquare. In the second case Theorem~\ref{th:weil} for the quadratic character gives $q/2+O_D(\sqrt q)$ nonsquare values, since $\delta_1\delta_2$ and $\delta_1/\delta_2$ have the same square class there. Both cases contradict the preceding count. The quadratic formula now puts the other two roots in $F(T_i)$ for each $i$, so the three fields coincide. As in the split case, we obtain a fractional linear template and the desired bound.

Finally suppose that $\Pi$ has a linear factor and an irreducible quadratic factor. Relabel so that $T_1\in \mathbb L$. Then $\mathbb L=F(T_1)$ and $[F(T_2):\mathbb L]=2$ by \eqref{eq:m:14}. The other root $T_3=S_1-T_1-T_2$ belongs to $F(T_2)$, and conjugation exchanges $T_2$ and $T_3$. By the degree formula there is a nonidentity fractional linear involution $\iota$ over $F$ and a degree-two rational function $R$ over $F$ such that
\[
 T_3=\iota(T_2),\qquad T_1=R(T_2),\qquad R\circ \iota=R.
\]
Every triple obtained in \eqref{eq:m:13} has the form $\{R(x),x,\iota(x)\}$ with $x=T_2(s)\in F$, even when $s$ is not rational. Hence each vertex $v$ of such a triple either belongs to $R(\mathbb P^1(F))$ or has $v-\iota(v)$ a noncube. Indeed, in the latter pair of positions $v$ and $\iota(v)$ are distinct members of the same independent class.

We show that $q/6+O_D(\sqrt q)$ vertices away from boundedly many exceptional values violate both alternatives. Write $R=A_0/B_0$ in lowest terms. The discriminant $\mathfrak D(Y)$ of the quadratic $A_0(Z)-YB_0(Z)$ is not a square even over $\overline F(Y)$, by the irreducibility argument over $\overline F$ and odd characteristic. As a polynomial it thus has a finite root of odd multiplicity. Exclude the degree drop, the finite value at infinity if any, and the zeros and poles in the character tests below. A nonsquare value $\mathfrak D(v)$ then implies $v\notin R(\mathbb P^1(F))$.

Write $Y-\iota(Y)=\Psi_1(Y)/\Psi_2(Y)$ in lowest terms. If $\iota$ is nonaffine, the difference has a simple finite pole. If $\iota$ is affine, its slope is $-1$ because it is a nonidentity involution in odd characteristic, so the difference has a simple finite zero. In either case $\Psi_1\Psi_2^2$ has a root of multiplicity not divisible by three. For a character $\psi$ of order six, the simultaneous conditions are
\[
 \psi^3(\mathfrak D(v))=-1,\qquad \psi^2\bigl(\Psi_1(v)\Psi_2(v)^2\bigr)=1,
\]
since $\Psi_1\Psi_2^2$ differs from $\Psi_1/\Psi_2$ by a cube. In the $2\times3$ expansion of their indicators the character products have arguments
\[
 \mathfrak D^{3e}(\Psi_1\Psi_2^2)^{2f},\qquad 0\le e<2,\quad 0\le f<3.
\]
For $e=1$ an odd multiplicity of $\mathfrak D$ stays odd in the product, even at a shared root. For $e=0$ and $f\ne0$ a multiplicity of $\Psi_1\Psi_2^2$ not divisible by three remains indivisible by three. Thus no nonconstant frequency gives a scalar times a geometric sixth power. Theorem~\ref{th:weil} bounds each nonconstant sum by $O_D(\sqrt q)$, while the constant term gives $q/6+O(1)$. This contradicts the fact that all but $O_D(\sqrt q)$ vertices belong to the indicated triples for sufficiently large $q$, excluding the last factorization.
\end{proof}

The hypothesis of nonzero derivatives enters when the $d_i$ distinct points of a fiber are used to prove proportionality of the remainders. A map with zero derivative, such as the map $x\mapsto ax^t$ of Section~\ref{sec:9}, can have fibers with fewer distinct points than its degree. Along any sequence of overcolorings in which a positive proportion of the vertices lie in triples covered by templates of degree at most $D$ with nonzero derivatives, Theorem~\ref{th:9b} shows that at least $\Omega_D(\sqrt q)$ templates are needed, with the constant depending also on the proportion. Theorem~\ref{th:9a} gives the same conclusion for pair classes.

\section{An upper bound at fourth powers}\label{sec:fourth}

We prove Theorem~\ref{h:fourth}. The proof combines a count of the pairs of cross edges sharing an endpoint with an exact common-neighbor count in $G_3(q)$. Throughout, $q=t^4$ with $t$ an odd prime power congruent to $2$ modulo $3$.

\begin{proof}[Proof of Theorem~\ref{h:fourth}]
Consider a complete proper coloring with $m$ classes. If $m\le d+1=(q+2)/3$, then $m\le q/2-t^2/12+1/2$ because $q=t^4$ and $t^2\ge25$. We may therefore assume that the coloring is an overcoloring. Let $b$ be the number of its pair classes, $S$ their union, $S'\coloneqq F\setminus S$ and $w\coloneqq|S'|$. Let $\mathfrak n$ be the minimum number of common neighbors of two distinct nonadjacent vertices.

For two pair classes let $e,j$ count their cross edges and the unordered pairs of cross edges sharing an endpoint. Because there is a cross edge, the possibilities for $(e,j)$ are $(1,0),(2,0),(2,1),(3,2),(4,4)$, and each satisfies $4(e-1)-3j\ge0$. Summing gives $4E-2b(b-1)-3J\ge0$, where $E$ is the number of edges between distinct pairs and $J$ is the sum over the pairs of the number of their common neighbors in $S$. Let $e_0$ count the edges from $S$ to $S'$. The classes are independent, so $E=bd-e_0/2$. Each pair is nonadjacent and so has at least $\mathfrak n$ common neighbors, and each common neighbor in $S'$ accounts for two edges from $S$ to $S'$. As the pairs are disjoint, $J\ge b\mathfrak n-e_0/2$. Substituting gives $b(4d-2(b-1)-3\mathfrak n)\ge e_0/2$. Each vertex of $S'$ has at most $w-1$ neighbors in $S'$, so $e_0\ge w(d-w+1)$ and
\[
 b\bigl(4d-2(b-1)-3\mathfrak n\bigr)\ge w(d-w+1)/2.
\]

We now compute $\mathfrak n$. Let $\rho$ be a cubic character of $\mathbb F_{t^2}$ of exact order three and take $\varkappa=\rho\circ N_{F/\mathbb F_{t^2}}$, of order three by surjectivity of the norm (the multiplicative groups are cyclic). Both characters are extended by zero. Write $\mathcal J(\rho)\coloneqq\sum_{x\in\mathbb F_{t^2}}\rho(x)\rho(1-x)$ and $\mathcal J(\varkappa)\coloneqq\sum_{x\in F}\varkappa(x)\varkappa(1-x)$. We show $\mathcal J(\varkappa)=-t^2$.

First $\mathcal J(\rho)$ is real since $x\mapsto x^t$ conjugates its summands. Also $|\mathcal J(\rho)|^2=t^2$: in the double sum for its squared modulus set $x=uy$ with $y\ne0,1$. This gives
\[
\sum_u\rho(u)\sum_{y\ne0,1}\rho\left(\frac{1-uy}{1-y}\right).
\]

For $u=1$ the inner sum is $t^2-2$; otherwise the fractional linear map ranges once over $\mathbb F_{t^2}\setminus\{1,u\}$, giving $-1-\rho(u)$. The sums of both $\rho$ and $\rho^2$ over $\mathbb F_{t^2}$ vanish, giving $t^2$ in total.

For $u,v\in \mathbb F_{t^2}$, the number of $x\in F$ of trace $u$ and norm $v$ is $1-\eta(u^2-4v)$ for the quadratic character $\eta$ of $\mathbb F_{t^2}$ extended by zero: the roots of $X^2-uX+v$ are either conjugate outside $\mathbb F_{t^2}$, repeated in $\mathbb F_{t^2}$, or distinct in $\mathbb F_{t^2}$ (in the last case neither has the prescribed trace and norm). The number of ordered pairs in $\mathbb F_{t^2}$ with sum $u$ and product $v$ is $1+\eta(u^2-4v)$. Weight both counts by $\rho(v)\rho(1-u+v)$ and sum. The first gives $\mathcal J(\varkappa)$, the second $\mathcal J(\rho)^2$, and their sum is zero by summing in $u$. This proves the claimed lift.

For $z\ne0$ with $z\notin H$, put $c=\varkappa(z)$. Nine times the common-neighbor count at $0,z$ equals
\[
\sum_{u\ne0,1}(1+c\varkappa(u)+\bar c\bar\varkappa(u))(1+c\varkappa(1-u)+\bar c\bar\varkappa(1-u)).
\]

The constant term contributes $q-2$, linear terms $-2(c+\bar c)=2$, mixed opposite-character terms $-2$ since $u/(1-u)$ ranges over $F^*\setminus\{-1\}$ and $\varkappa(-1)=1$. The remaining terms are $2\operatorname{Re}(c^2 \mathcal J(\varkappa))=t^2$. By translation every two distinct nonadjacent vertices have exactly $(q+t^2-2)/9$ common neighbors, and $9\mathfrak n=q+t^2-2$.

With this value of $\mathfrak n$ and $2b=q-w$, the inequality of the first step reads
\[
b(w+4/3-t^2/3)\ge w(d-w+1)/2.
\]

If $w<t^2$, then
\[
w+4/3-t^2/3\ge w\frac{d-w+1}{q-w}= w/3-\frac{2w(w-1)}{3(q-w)}\ge w/3-2/3
\]
since $w^2\le q$, and thus $w\ge t^2/2-3$. In either case $w\ge t^2/2-3$. By Lemma~\ref{lem:over} the classes in $S'$ have size at least three, so $m\le b+w/3=q/2-w/6\le q/2-t^2/12+1/2$.
\end{proof}

\section{Linked matchings}\label{sec:linked}

The pair classes of a complete proper coloring of $G_3(q)$ are disjoint pairs with an edge between any two of them. We show that such families have the edge statistics of random pairs and few repeated differences. Throughout, $q\equiv1\pmod6$.

\subsection{Stability for pairs}\label{aux:I2}

We compare the neighborhoods of the individual vertices with the common neighborhoods of the pairs.

Let $\mathcal P$ consist of $b\ge1$ disjoint pairs of vertices, which
need not be independent. Write $S$ for their union, $E$ for the number
of edges joining distinct pairs and $N(a)$ for the neighborhood of $a$.
Put
\[
 J\coloneqq\sum_{\{a,a'\}\in\mathcal P}|S\cap N(a)\cap N(a')|,
 \qquad R\coloneqq b\sqrt q+b^{3/2}q^{1/4}.
\]

\begin{proposition}\label{res:I2:1}
If every two distinct pairs in $\mathcal P$ are joined by an edge, then
\[
  E=2b^2/3+O(R),\qquad J=2b^2/9+O(R).
\]
At most $4E-2b(b-1)-3J=O(R)$ unordered comparisons of distinct pairs
have two or three cross edges. As $b/\sqrt q\to\infty$, the proportions
with one and four cross edges tend to $8/9$ and $1/9$, respectively.
\end{proposition}

\begin{proof}
For a pair of pairs let $e$ count cross edges and $j$ count unordered pairs of these edges sharing an endpoint. The possible $(e,j)$ are $(1,0),(2,0),(2,1),(3,2),(4,4)$. Thus $4(e-1)-3j\ge0$, with equality only for one or four edges and slack at least one otherwise. The sums of $e$ and $j$ over all comparisons are $E$ and $J$, since a common neighbor cannot equal either endpoint. The number of comparisons with two or three cross edges is therefore at most
\begin{equation}\label{eq:I2:2}
4E-2b(b-1)-3J.
\end{equation}

For singletons $A=\{a\}$ from $S$, or separately pairs $A\in\mathcal P$, put $f_A(y)=\prod_{a\in A}1_{y-a\in H}$. Within each family the sets are disjoint. For distinct sets in either family their roots are disjoint, so expand the centered products and apply~\cite[Corollary~3.3]{AP} at at most four roots. The main terms cancel for off-diagonal pairs and each diagonal contributes $O(q)$. Thus we have
\[
\sum_{y\in F}\bigg(\sum_A(f_A(y)-3^{-|A|})\bigg)^2\ll bq+b^2\sqrt q.
\]

Summing the inner expression over $S$ incurs error $O(R)$ by Cauchy--Schwarz. The singleton and pair families respectively give $E=2b^2/3+O(R)$ (removing at most $b$ internal edges) and $J=2b^2/9+O(R)$. The quadratic terms cancel in~\eqref{eq:I2:2}. When $R=o(b^2)$, the mean edge count tends to $4/3$, which forces the claimed proportions among the two surviving patterns.
\end{proof}

\subsection{Overlaps of linked matchings}\label{aux:I4}

We bound the overlaps of two linked matchings and then specialize to two copies of the same matching, which gives an estimate for its additive energy. Write $q=p^n$ and $\cubeind(z)\coloneqq1_H(z)-1/3$, including $\cubeind(0)=-1/3$. An \emph{oriented matching} is a set $U\subset F^2$ of ordered pairs whose $2|U|$ entries are distinct. It is \emph{linked} if every two of its pairs have a cross edge in $G_3(q)$, with no condition on the two entries of a single pair. Signs of differences do not matter because $-1$ is a cube. All implicit constants in this section are absolute.

The main restriction obtained here is on \emph{two} matchings, neither of which has to be parametrized. For example, for arbitrary linked $U,V$ and any $\varsigma_1\ne\varsigma_2$,
\begin{equation}\label{eq:I4:1}
|(U+(\varsigma_1,\varsigma_2))\cap V|\ll\sqrt q.
\end{equation}

The diagonal shifts can be accounted for in aggregate. As a consequence, a linked matching $U$ of size $b$ with $|U-U|\le c_0b$ has $b\ll c_0\sqrt q$, and a linked matching supported on the graph of any $\mathbb F_p$-affine map $F\to F$ has $b\ll q^{3/4}$. The proof uses a second-moment estimate on one endpoint at a time rather than a character estimate on the graph of the mate function.

\begin{lemma}\label{res:I4:1}
For $U=\{(x_i,z_i):1\le i\le \mathfrak m\}$ a linked oriented matching, put
\[
L_{ij}=\cubeind(x_i-x_j)+\cubeind(x_i-z_j),\qquad
 P_{ij}=3\cubeind(z_i-x_j)\cubeind(z_i-z_j),\qquad
 B_{\mathfrak m}=\mathfrak m\sqrt q+\mathfrak m^{3/2}q^{1/4}.
\]

Then $\sum_{i,j}|L_{ij}-P_{ij}|\ll B_{\mathfrak m}$.
\end{lemma}

\begin{proof}
If the four cross-edge indicators in row order are $a,b',c,d$, the identity in question is $3(a+b')-2=(3c-1)(3d-1)$. With exactly one edge, the two sides equal $1$ if the edge is in the first row and $-2$ otherwise; with four edges both are $4$. By Proposition~\ref{res:I2:1}, applicable since the pairs are disjoint and linked, there are $O(B_{\mathfrak m})$ remaining unordered comparisons. Double this for the orders, add the $\mathfrak m$ diagonal entries, and use boundedness. In particular, this applies afresh to every submatching.
\end{proof}

For $u\ne0$ we have
\[
\cubeind(u)=\tfrac13(\varkappa(u)+\varkappa(u)^2).
\]

\begin{lemma}\label{res:I4:2}
Suppose $G_1,\dots,G_{\mathfrak m}$ are uniformly bounded functions on $F$, each given away from $O(D)$ exceptional points by a sum of $O(1)$ bounded-coefficient terms $\varkappa(W(T))$, with $D\ge1$. Here $W$ is a nonzero rational function over $F$; all finite zeros and poles in the $j$th list belong to a set $Z_j\subset\overline F$ of size $O(D)$, and the exceptional points include any undefined evaluations. Suppose each term in list $j$ has some finite root or pole of order nonzero modulo three, belonging to at most $O(1)$ of the sets $Z_k$ (including $Z_j$). For any set $X\subset F$ of size $\mathfrak m$,
\begin{equation}\label{eq:I4:4}
\left|\sum_{u\in X}\sum_{j=1}^{\mathfrak m} G_j(u)\right|
 \ll \mathfrak m\sqrt q + \mathfrak m^{3/2}D^{1/2}q^{1/4}\eqqcolon B_{\mathfrak m}(D).
\end{equation}
The constants depend only on the absolute bounds in the hypotheses.
\end{lemma}

\begin{proof}
In $\sum_{u\in F}|\sum_jG_j(u)|^2$, for each $j$ exclude those $k$ containing a chosen witness of any term of $j$ in $Z_k$. This costs $O(mq)$ by boundedness. For the other ordered pairs, every product with a conjugate term has a nonzero order modulo three at the first term's witness. Outside zeros and poles, replace the denominator $Q$ in a quotient $P/Q$ by multiplication by $Q^2$, and conjugation by squaring the character. The resulting polynomial has the same order modulo three there at the level of divisors, and $O(D)$ distinct geometric roots (one can use reduced quotients). Thus it is not geometrically a scalar times a cube. Theorem~\ref{th:weil} gives $O(D\sqrt q)$ for the complete sum; removing zeros, poles and exceptional inputs costs $O(D)$. This gives second moment $O(\mathfrak mq+\mathfrak m^2D\sqrt q)$. Cauchy--Schwarz over $X$ proves \eqref{eq:I4:4}.
\end{proof}

We use the following elementary facts about maps. Write $f(T)=R(T)^{p^r}$ with $0\le r<n$, rational $R$ of degree at most $D$ and $R'\ne0$. These maps act on $\mathbb P^1(F)$; applications to a matching only use finite values. Any nonconstant rational function can be put in this form on $F$ by removing powers of Frobenius and reducing the exponent modulo $n$: in a coprime quotient a vanishing derivative forces both numerator and denominator to have vanishing derivative, hence both are $p$th powers over the perfect field $F$. For $a\in F$ write $a^{[-r]}$ for the unique $p^r$th root in $F$. Then
\begin{equation}\label{eq:I4:5}
\cubeind(f(u)-a)=\cubeind(R(u)-a^{[-r]})
\end{equation}
where defined, since Frobenius preserves the cubes and zero. Except for $O(D)$ target values $a$, the rational function $R(T)-a^{[-r]}$ has a finite simple zero: writing $R=P/Q$ in coprime form, discard the image of infinity and the images under $f$ of the roots of $P'Q-PQ'$, a nonzero polynomial of degree at most $2D$. For any other target the numerator has full positive degree, no root in common with $Q$, and no repeated root.

For a fractional-linear bijection $M$ over $F$, if $r\ne0$ or $R\ne M$ as rational functions, then
\begin{equation}\label{eq:I4:6}
\#\{u\in F:f(u)=M(u)\text{ finite}\}\le (D+1)\sqrt q.
\end{equation}

For $r=0$ use the polynomial of degree at most $D+1$ obtained by clearing denominators. For $r>0$ one may clear either $R^{p^r}=M$ or $R=M^{p^{n-r}}$ at field inputs; neither is an identity by the nonzero derivatives of $M$ and $R$. The degrees are at most $Dp^r+1$ and $D+p^{n-r}$, respectively; use the equation with smaller Frobenius exponent.

\begin{theorem}\label{res:I4:3}
Let $U,V$ be linked oriented matchings, $M(T)=(g_1T+g_2)/(g_3T+g_4)$ with $g_1g_4-g_2g_3\ne0$, and $f=R^{p^r}$ as in~\eqref{eq:I4:5}, with $r\ne0$ or $R\ne M$. Then
\begin{equation}\label{eq:I4:7}
\#\{(x,z)\in U:(M(x),f(z))\in V\}\ll D\sqrt q.
\end{equation}
This includes \eqref{eq:I4:1}. It also allows a Frobenius power on the first map by applying its inverse to both coordinates of $V$ and renormalizing the second exponent, since Frobenius preserves linkage.
\end{theorem}

\begin{proof}
Start with the pairs counted in~\eqref{eq:I4:7}, so their images are disjoint, finite, and linked. For a pair $(y,w)$ in this collection discard it if $f(y)=M(y)$ or $f(w)=M(w)$ with both values finite, or if $M^{-1}(f(w))=\infty$. These cost $O(D\sqrt q)$ by~\eqref{eq:I4:6} and distinctness of the $f(w)$. Also discard the $O(D)$ pairs for which $M(y)$ is an exceptional target in the simple-zero assertion after \eqref{eq:I4:5}, using injectivity of $M$. Split the rest into at most three submatchings according to the value $\omega_0=\varkappa(g_3x+g_4)$ on the first coordinate $x$ (nonzero since $M(x)$ is finite). Fix one part $\{(x_i,z_i)\}$ of size $\mathfrak m>0$. Write $L,P$ as in Lemma~\ref{res:I4:1}, and $\widetilde L,\widetilde P$ for the corresponding arrays on the transformed matching in the same order. Lemma~\ref{res:I4:1} and boundedness imply
\begin{equation}\label{eq:I4:8}
\sum_{i,j} L_{ij}\widetilde L_{ij}=\sum_{i,j}P_{ij}\widetilde P_{ij}+O(B_{\mathfrak m}).
\end{equation}
First evaluate the left side. Fix $(y,w)=(x_j,z_j)$, write $v=M^{-1}(f(w))$, and vary $u=x_i$. The three roots $y,w,v$ are distinct: $y\ne w$, $M(y)\ne f(w)$ by the transformed pair condition, and $M(w)\ne f(w)$ by the discard (including the case $M(w)=\infty$). For $\omega\in\{1,\exp(2\pi\mathrm i/3),\exp(4\pi\mathrm i/3)\}$ put $\cubeind_\omega(z)=1_{\varkappa(z)=\omega}-1/3$. Away from the three roots, the product of row sums on the chosen part is
\begin{equation}\label{eq:I4:9}
[\cubeind(u-y)+\cubeind(u-w)] [\cubeind_\omega(u-y)+\cubeind_{\omega_j}(u-v)].
\end{equation}

Indeed, $M(u)-M(y)=(g_1g_4-g_2g_3)(u-y)/((g_3u+g_4)(g_3y+g_4))$, so $\omega=\omega_0^2/\varkappa(g_1g_4-g_2g_3)$ is fixed. Similarly $M(u)-f(w)=(g_1-g_3f(w))(u-v)/(g_3u+g_4)$ with nonzero leading coefficient since $v$ is finite, so $\omega_j=\omega_0/\varkappa(g_1-g_3f(w))$. Use \eqref{eq:I4:9} as a function on all of $F$ for the second moment; no denominator restriction is imposed outside the sample set. The roots cost $O(\mathfrak m)$ in the sampled double sum.

In the character expansion of~\eqref{eq:I4:9}, the only constant term comes from the two tests at $y$. Its coefficient is the average of $(1_{\ell_0=1}-1/3)(1_{\ell_0=\omega}-1/3)$ over the three values $\ell_0$ of $\varkappa$, namely
\[
\mathfrak k=\begin{cases}2/9&\omega=1,\\-1/9&\omega\ne1.\end{cases}
\]

All other terms, after reducing exponents modulo three, have a nontrivial order at one of the distinct roots. Each root appears in at most three lists, since $y,w,v$ each range injectively. Applying Lemma~\ref{res:I4:2} with $D=1$ to \eqref{eq:I4:9} minus its constant coefficient yields
\begin{equation}\label{eq:I4:11}
\sum_{i,j} L_{ij}\widetilde L_{ij}=\mathfrak k \mathfrak m^2+O(B_{\mathfrak m}).
\end{equation}

For the right side of~\eqref{eq:I4:8} vary $u=z_i$ instead. The summand divided by nine is
\begin{equation}\label{eq:I4:12}
\cubeind(u-y)\cubeind(u-w)\cubeind(R(u)-M(y)^{[-r]})\cubeind(R(u)-f(w)^{[-r]}).
\end{equation}

At poles set the function to zero; there are none in the sampled set. Every term in the character expansion away from poles and zeros includes the third test with exponent one or two. It has a finite simple root $\alpha$ by the discard. This root is not $y$ by $f(y)\ne M(y)$ (a pole of $R$ cannot be a root), and is not $w$ because $f(w)\ne M(y)$. It is neither a pole nor a zero of the fourth test, again since $f(w)\ne M(y)$. Thus no other factor changes the order at $\alpha$. Across all lists this witness is in at most two linear-root lists and at most two rational-fiber lists, by injectivity of $y,w,M(y),f(w)$ in their respective roles and because $R(\alpha)$ is fixed. Common denominator roots cause no problem: none is a witness. All zeros and poles in one list number $O(D)$. Lemma~\ref{res:I4:2} on the sample $\{z_i\}$ therefore bounds the right-hand sum in~\eqref{eq:I4:8} by $O(B_{\mathfrak m}(D))$.

Together \eqref{eq:I4:8}--\eqref{eq:I4:12} give $\mathfrak m^2\ll \mathfrak m\sqrt q+\mathfrak m^{3/2}D^{1/2}q^{1/4}$, since $|\mathfrak k|\ge1/9$. Either the first term controls $\mathfrak m^2$, giving $\mathfrak m\ll\sqrt q$, or the second does, giving $\mathfrak m\ll D\sqrt q$ after division and squaring. Summing over the three parts and restoring the discarded pairs proves~\eqref{eq:I4:7}.
\end{proof}

\begin{lemma}\label{res:I4:4}
For $f=R^{p^r}$ as in~\eqref{eq:I4:5}, a linked oriented matching on $z=f(x)$ has size $O(D\sqrt q)$, with no exclusion on the relation of $R$ to a fractional-linear map.
\end{lemma}

\begin{proof}
Discard pairs $(y,w)$ where $y$ is an exceptional target in the simple-zero assertion after \eqref{eq:I4:5}, costing $O(D)$. For the remaining $\mathfrak m$ pairs multiply the identity of Lemma~\ref{res:I4:1} with its allowed error by $\cubeind(x_i-x_j)$ and sum. The left-hand sum is $(2/9)\mathfrak m^2+O(B_{\mathfrak m})$: in $\cubeind(u-y)^2+\cubeind(u-y)\cubeind(u-w)$ the square has constant coefficient $2/9$ off the roots and the other terms have a nonzero order at $y$ or $w$, so use Lemma~\ref{res:I4:2} with the disjoint lists $\{y,w\}$. The right-hand sum, apart from a factor three, uses
\[
\cubeind(u-y)\cubeind(R(u)-y^{[-r]})\cubeind(R(u)-w^{[-r]})
\]
on $u=x_i$. A simple root of the middle test is not $y$ since $f(y)=w\ne y$, and is not a zero or pole of the last test. The witness occurs in $O(1)$ lists by distinctness of the endpoints, as in~\eqref{eq:I4:12}. Lemma~\ref{res:I4:2} gives $O(B_{\mathfrak m}(D))$ and the same inequality as in Theorem~\ref{res:I4:3} finishes the proof.
\end{proof}

\begin{theorem}\label{res:I4:5}
Let $U$ be any linked oriented matching of size $b\ge1$. Define $r(\varsigma_1,\varsigma_2)=|U\cap(U+(\varsigma_1,\varsigma_2))|$. Then
\begin{equation}\label{eq:I4:14}
E_+(U)\coloneqq \sum_{\varsigma_1,\varsigma_2\in F}r(\varsigma_1,\varsigma_2)^2\ll b^2\sqrt q,\qquad
 |U-U|\gg b^2/\sqrt q.
\end{equation}
If the coordinates are nonzero, the analogous statements hold for coordinatewise ratios in $(F^*)^2$, with $E_\times$ in place of $E_+$. The multiplicative energy bound for quadruples with equal coordinatewise products also holds allowing zeros. Both energy statements hold as well for the full directed mate relation containing both orientations, with a change of absolute constant.
\end{theorem}

\begin{proof}
For $\varsigma_1\ne\varsigma_2$ use \eqref{eq:I4:1} with $V=U$ and $\sum r=b^2$. For $s=t$, let $\beta_d$ count pairs with $z-x=d$. Each $\beta_d\ll\sqrt q$ by Lemma~\ref{res:I4:4} with $f(T)=T+d$. Then
\[
\sum_\varsigma r(\varsigma,\varsigma)=\sum_d \beta_d^2\ll b\sqrt q,
 \qquad \sum_\varsigma r(\varsigma,\varsigma)^2\le b\sum_\varsigma r(\varsigma,\varsigma)\ll b^2\sqrt q.
\]

The difference-set bound follows by Cauchy--Schwarz. For ratios use $M(T)=\varsigma_1T$, $R(T)=\varsigma_2T$ with $\varsigma_1,\varsigma_2\in F^*$ for the unequal multipliers and group the equal-multiplier comparisons by $z/x$ instead. Lemma~\ref{res:I4:4} applies to $f(T)=dT$ for $d\ne0$. For the full directed relation split into the two oriented matchings; each overlap is a sum of four overlaps between oriented matchings, each bounded off the diagonal by Theorem~\ref{res:I4:3}. The diagonal multiplicities of $z-x$ or $z/x$ are bounded by summing the two applications of Lemma~\ref{res:I4:4}, so the same proof works. On nonzero coordinates equal products are equivalent to equal ratios after exchanging two entries of the quadruple. If a product has a zero coordinate, both sides of its equality must use a point with zero in that coordinate, unique in either relation; this adds only $O(b^2)$ quadruples.
\end{proof}

For instance, if $U$ is contained in a translate of an additive subgroup of $F^2$ of order $N$, then $|U-U|\le N$ and $b\ll N^{1/2}q^{1/4}$. Taking the subgroup $\{(x,A(x)):x\in F\}$ for any additive map $A$ gives the $q^{3/4}$ assertion. More generally $|U-U|\le c_0b$ gives $b\ll c_0\sqrt q$. These assertions apply to submatchings as well. Consequently a linked matching of size $\gg q$ cannot be covered by $o(q^{1/4})$ graphs of affine maps, even if each pair may be oriented separately, nor by a union of curves as in Lemma~\ref{res:I4:4} with sum of degrees $o(\sqrt q)$.

\section{Centered comparisons}\label{sec:comparisons}

We prove Proposition~\ref{h:matching}. We measure the deficit from the limiting comparison score by counting forbidden patterns, use the resulting column tests to study uniqueness, and then estimate the score along curves defined over subfields.

Let $q=p^n\equiv1\pmod6$, $A\coloneqq1_H$ and $\cubeind=A-1/3$, also at zero. A matching $U\subset F^2$ has all $2b$ entries distinct, $b=|U|\ge\epsilon q$ for fixed $\epsilon>0$. Write $X,Y$ for the sets of first coordinates of rows and columns respectively (both equal to the first projection of $U$ when comparing $U$ with itself). All comparisons are ordered, including the diagonal. Put
\[
S_U(x,z)\coloneqq\sum_{(y,w)\in U}\cubeind(x-y)\cubeind(z-y)\cubeind(z-w),\qquad
 \Sigma(U)\coloneqq\sum_{(x,z)\in U}S_U(x,z).
\]

None of the results of this section requires linkage or a bound on the overlaps $|U\cap(U+(\varsigma_1,\varsigma_2))|$. The result on curves permits \emph{different curves for different small pieces of the rows}, while testing against the entire unrestricted column matching. For $q=m^2$ it rules out, among others, the full class of translations chosen arbitrarily on each of the $m$ parallel $\mathbb F_m$-lines, even with arbitrary deletions and with no assumption on orientations beyond the given representation.

\subsection{A one-sided deficit}

\begin{lemma}\label{res:I5:1}
Put $(a,b',c,d)=(A(x-y),A(x-w),A(z-y),A(z-w))$. Let $N$ be the number of comparisons having $a+c+d=2$. Then
\begin{equation}\label{eq:I5:2}
\frac{\Sigma(U)}{b^2}=\frac2{27}-\frac{N}{3b^2}+O_\epsilon(q^{-1/4}).
\end{equation}
Call a comparison bad if either $a+c+d=2$ or $a+b'+d=2$. The number of bad comparisons is between $N$ and $2N$. In particular, the non-strict uniform limsup is at most $2/27$, and along any sequence $q\to\infty$ the quotient tends to $2/27$ if and only if the bad fraction tends to zero. On every nonbad comparison,
\begin{equation}\label{eq:I5:3}
(a=1\text{ or }d=1)\quad\Longrightarrow\quad b'=c.
\end{equation}
\end{lemma}

\begin{proof}
For $k=a+c+d$ the product $(3a-1)(3c-1)(3d-1)$ takes the four successive values $-1,2,-4,8$ for $k=0,1,2,3$. Thus exactly
\begin{equation}\label{eq:I5:4}
S_U(x,z)=\frac{2b}{27}+\frac19\sum_{(y,w)\in U}\big(\cubeind(x-y)+\cubeind(z-y)+\cubeind(z-w)\big)-\frac13 N_{x,z},
\end{equation}
where $N_{x,z}$ counts the first kind of violation in that row. For any set $\mathcal S$ of $b$ distinct coordinates, the second-moment estimate in the proof of Lemma~\ref{res:I4:2} gives
\begin{equation}\label{eq:I5:5}
\sum_{v\in F}\Big|\sum_{j\in\mathcal S}\cubeind(v-j)\Big|^2\ll bq+b^2\sqrt q.
\end{equation}
Indeed, off zero $\cubeind=(\varkappa+\varkappa^2)/3$, and each term has its own root $j$ of order $1$ or $2$, with the single exception $v=j$ per list. Applying Cauchy--Schwarz to~\eqref{eq:I5:5} on any $b$ distinct inputs bounds the sum of absolute values by $O(b\sqrt q+b^{3/2}q^{1/4})$. This proves~\eqref{eq:I5:2} by~\eqref{eq:I5:4}. Since $-1$ is a cube, transposition interchanges $b',c$ and leaves $a,d$ unchanged. This gives the bounds on the union. If $a+d=1$, both middle bits must be zero on a nonbad comparison; if $a+d=2$, both must be one. This proves~\eqref{eq:I5:3}.
\end{proof}

We call a sequence of matchings with $\Sigma(U)/b^2\to2/27$ \emph{saturating}. Every linked matching comes close to this value. Indeed, multiplying the identity of Lemma~\ref{res:I4:1} by $\cubeind(x_i-x_j)$ and summing as in the proof of Lemma~\ref{res:I4:4} gives $3\Sigma(U)=2b^2/9+O(b\sqrt q+b^{3/2}q^{1/4})$ for every linked $U$, so dense linked matchings are saturating. Two consequences used below are that on any saturating sequence all but $o(q)$ rows have $S_U(x,z)\ge b/27$ (by~\eqref{eq:I5:4}, \eqref{eq:I5:5}, and $N=o(b^2)$), and that for \emph{any} subcollection of $l$ rows of $U$, their total score is at most $2bl/27+O_\epsilon(b^2 q^{-1/4})$. For the latter bound keep the absolute values in the application of~\eqref{eq:I5:5}.

\subsection{Uniqueness from dense column tests}

\begin{lemma}\label{res:I5:2}
Let $V$ be any column matching of size $v\ge\varrho q$, $\varrho>0$ fixed. For $x\ne z$ say $(x,z)$ is a candidate if over the columns of $V$ both $a$ and $d$ have averages at least $1/5$, and the bad fraction is at most $1/100$. The bipartite graph of candidates, on two copies of $F$, has maximum degree $O_\varrho(1)$, and only $O_\varrho(1)$ vertices on either side have degree at least two.
\end{lemma}

\begin{proof}
Fix $x$ with $l>0$ candidates $z$. On the set of columns $\mathcal C$ where $a=1$, of size at least $v/5$, let $\xi_y=2b'-1$. On a nonbad column, $\xi_y \cubeind(z-y)\ge1/3$ by~\eqref{eq:I5:3}; on every other column it is at least $-2/3$. Therefore
\[
l(v/15-v/100)\le \sum_{(y,w)\in\mathcal C}\xi_y\sum_z \cubeind(z-y)
 \ll\sqrt{v(lq+l^2\sqrt q)}.
\]

Here the $y$ are distinct, $\cubeind$ is even and \eqref{eq:I5:5} applies to the $l$ distinct candidates. Squaring and absorbing the $O(vl^2\sqrt q)$ term for sufficiently large $q$ gives $l\ll q/v$. Reversing both rows and columns permutes $(a,b',c,d)$ to $(d,c,b',a)$ and preserves the test, so the degree bound holds on both sides.

For each $x$ of degree at least two choose two distinct candidates $z_1,z_2$. The triples $(x,z_1,z_2)$ have three distinct entries and each field element occurs in $O_\varrho(1)$ triples by the degree bound. For each triple the test
\[
\mathcal I_x(y)=A(x-y)\,1_{A(z_1-y)\ne A(z_2-y)}
\]
can fire on at most $2v/100$ columns by \eqref{eq:I5:3}. But for $l$ triples the complete second moment of $\sum_x(\mathcal I_x-4/27)$ is $O_\varrho(lq+l^2\sqrt q)$: expand the disagreement as $A_1+A_2-2A_1A_2$, where $A_i=A(z_i-y)$, then expand each $A$ as $1/3+\cubeind$. The constant is $(1/3)(2/3-2/9)=4/27$ and every other term has a root in the triple with nonzero order modulo three and bounded list multiplicity. The second-moment estimate in the proof of Lemma~\ref{res:I4:2} applies with the three inputs in each triple exceptional. Cauchy--Schwarz on the $v$ first coordinates now gives
\[
(4/27-2/100)lv\ll_\varrho \sqrt{v(lq+l^2\sqrt q)}.
\]

As before, squaring and absorbing the second term gives $l=O_\varrho(1)$. The same holds on the other side by reversal.
\end{proof}

\begin{corollary}\label{res:I5:3}
Along any saturating sequence, for \emph{every} choice of $V\subset U$ of size $\ge\varrho q$, all but $o(q)$ rows of $U$ are the unique candidates at their first endpoint for $V$. Moreover there exists an ordered sample of $O(\log q)$ columns of $V$, with repetitions allowed, such that given just the sample and the set $X$ one recovers the mate at all but $o(q)$ points of $X$ by the rule below. All error estimates are uniform in $V$ for fixed $\varrho$.
\end{corollary}

\begin{proof}
The number of bad comparisons against $V$ is $o(q^2)$ by Lemma~\ref{res:I5:1}. Thus all but $o(q)$ rows have bad fraction at most $1/1000$ against $V$. By~\eqref{eq:I5:5} with $v$ in place of $b$, all but $o(q)$ rows have both relevant marginals at least $1/4$ against $V$; here $x$ and $z$ separately run over distinct inputs. Lemma~\ref{res:I5:2} then proves uniqueness, with only $O_\varrho(1)$ additional exceptions.

Choose $k$ independent uniform columns of $V$. Simultaneously approximate the three averages (two marginals and bad fraction) for every possible row to within $10^{-3}$. For completeness, if $\mathcal X$ is a centered indicator then $|\mathcal X|\le1$, so for $|\theta|\le1$ the exponential series gives $\mathbb E e^{\theta\mathcal X}\le1+\theta^2\le e^{\theta^2}$ since $\sum_{j\ge2}1/j!<1$. Applying Markov's inequality to both signs at $\theta=10^{-3}/2$ gives failure probability at most $2e^{-k\cdot10^{-6}/4}$ per average. Taking $k=\lceil 4\cdot10^{6}\log(12q^2)\rceil$ gives positive probability of simultaneous success. For each $x\in X$ output the unique $z\ne x$, if any, whose sample marginals are both at least $23/100$ and whose sample bad fraction is at most $1/200$. Every passing pair is a candidate for $V$, and all the rows with true marginals at least $1/4$ and true bad fraction at most $1/1000$ pass. The uniqueness conclusion gives the claim.
\end{proof}

In particular, two saturating matchings sharing $\ge\varrho q$ identical ordered pairs must agree on all but $o(q)$ of their common first endpoints, by taking the same $V$ in both.

\subsection{Cancellation along subfield curves}

Write $\mathbb K=\mathbb F_{q_0}\subset F$ with ${q_0}=p^e$, $q={q_0}^f$ ($f=n/e$). Use $[i]$ on coefficients or field elements for $p^i$-Frobenius, with exponents taken modulo $n$ on $F$, and $\sigma=[e]$. On rational functions a superscript $\sigma$ acts only on coefficients.

\begin{lemma}\label{res:I5:4}
Let $W\in F(T)^*$ have at most $L$ distinct finite geometric zeros and poles. Suppose at some finite $\alpha$ its order is prime to three and all $W^{\sigma^j}$ for $1\le j<f$ have order zero there. Then, omitting finite zeros and poles,
\begin{equation}\label{eq:I5:9}
\left|\sum_{\zeta\in \mathbb K}\varkappa(W(\zeta))\right|\ll fL\sqrt{q_0}.
\end{equation}
\end{lemma}

\begin{proof}
We use the Dirichlet character form of Weil's bound as stated by Keating and Rudnick~\cite[\S3.4, (3.31)--(3.33)]{KR} for polynomials of degree one: for a nontrivial character modulo $Q\in \mathbb K[T]$ of degree at least two, zero on nonunits, the sum over monic linear polynomials is bounded by $(\deg Q-1)\sqrt{q_0}$ (the von Mangoldt weight is one there). We only need primitive characters. For degree one the sum vanishes by ordinary character orthogonality.

Factor $W=c\prod_P P^{u_P}$ over $F$ with distinct monic irreducibles and nonzero signed exponents. For a root $\alpha_P$ of $P$ of degree $d_P$ over $F$, let $Q_P$ be its minimal polynomial over $\mathbb K$. On polynomials $G\in \mathbb K[T]$ coprime to all $Q_P$ take the product of characters
\[
\prod_P \varkappa\big(\operatorname{Norm}_{\mathbb F_{q^{d_P}}/F}(G(\alpha_P))\big)^{u_P}.
\]

Each factor depends only on the residue modulo $Q_P$; at $G=T-\zeta$ the product equals $\varkappa(W(\zeta))$ up to a constant of modulus one, since the norm is $(-1)^{d_P}P(\zeta)$. The product of the \emph{distinct} $Q_P$ has degree at most $f\sum_P d_P\le fL$ (finite fields are perfect).

For the factor $P$ through $\alpha$, its $f$ coefficient conjugates are distinct: otherwise some nontrivial conjugate of $W$ would have nonzero order at $\alpha$. Their product is $Q_P$, since the ${q_0}$-power orbit of $\alpha$ is the union of the $f$ conjugates of its $q$-power orbit. No other factor of $W$ has this $Q_P$, again by the order hypothesis. Hence $\mathbb K(\alpha)=\mathbb F_{q^{d_P}}$, and the corresponding local character is nontrivial by surjectivity of the norm (raise a generator to $(q^{d_P}-1)/(q-1)$) and $3\nmid u_P$. By the Chinese remainder theorem this component remains nontrivial in the product. Combine equal moduli and remove trivial local components, obtaining a primitive nontrivial character of squarefree modulus of degree at most $fL$. Its linear sum differs from the required sum, up to the constant, by at most $fL$ omitted inputs. The quoted bound proves~\eqref{eq:I5:9}.
\end{proof}

\begin{lemma}\label{res:I5:5}
Suppose $P,R\in F(T)$ are nonconstant, have nonzero derivatives and degrees at most $D$, and $0\le r,r'<e$. Assume $(P,r)\ne(R,r')$. Consider the parametrization, at finite values only,
\begin{equation}\label{eq:I5:11}
(x,z)=(P(\zeta)^{p^r},R(\zeta)^{p^{r'}}),\qquad \zeta\in \mathbb K.
\end{equation}
For any column matching $U$ of size $b\ge\epsilon q$ and any fixed $\upsilon>0$, the number of parameters at which $|S_U(x,z)|\ge\upsilon b$ is
\begin{equation}\label{eq:I5:12}
O_{\epsilon,\upsilon}(fD\sqrt{q_0}).
\end{equation}
The constant is independent of $p,n,e,D$ and the coefficients. In particular, this bounds the number of distinct high-scoring pairs on the curve.
\end{lemma}

\begin{proof}
We can assume $fD<c\sqrt{q_0}$ for a sufficiently small positive $c=c(\epsilon,\upsilon)$, since otherwise \eqref{eq:I5:12} is trivial. In particular, $D\le\sqrt q$. Frobenius preserves $\cubeind$ including at zero. For a column $(y,w)$ the three arguments of $\cubeind$ may thus be replaced by
\begin{equation}\label{eq:I5:13}
P-y^{[-r]},\quad R-y^{[-r']},\quad R-w^{[-r']}.
\end{equation}
We show that except for $O(fD\sqrt q)$ values of $y$, the first two functions in~\eqref{eq:I5:13}, \emph{together with all their coefficient conjugates} for $0\le i<f$, have pairwise disjoint simple finite zero sets of full degrees, avoiding all conjugate poles of $P,R$.

For either map $B=P,R$, with associated exponent $u=r,r'$ respectively, remove the target at infinity if finite and the finite critical values (in the unshifted target variable, and then undo the target twist). For $B=B_1/B_2$ reduced, the polynomial $B_1'B_2-B_1B_2'$ is nonzero of degree at most $2D$, so this costs $O(D)$ targets and ensures full simple finite fibers, also after conjugation. Removing targets whose untwisted-index fiber $B-y^{[-u]}$ meets any of the at most $2fD$ conjugate poles costs $O(fD)$ more; conjugating back covers every index.

For a collision of two distinct labeled fibers, conjugate back so the first has index zero. The equations are now
\[
B(\zeta)=y^{[-u]},\qquad C^{\sigma^j}(\zeta)=y^{[je-v]},
\]
where $(B,u),(C,v)$ are from the two labeled maps and $0\le j<f$. Set $k\equiv je-v+u\pmod n$, $0\le k<n$. If $k\le n/2$ the inputs satisfy $B(\zeta)^{p^k}=C^{\sigma^j}(\zeta)$, otherwise they satisfy $B(\zeta)=(C^{\sigma^j}(\zeta))^{p^{n-k}}$, since the displayed values lie in $F$. For a positive Frobenius exponent these cannot be rational identities by the nonzero derivatives. For $k=0$ we must have $u=v,j=0$ since $0\le u,v<e$; distinct labels then give distinct rational functions by hypothesis. Clearing denominators gives at most $D(1+\sqrt q)$ geometric inputs in each case, each determining at most one $y$. There are at most $4f$ choices after normalization, proving the exceptional count.

Discard the columns with these exceptional first coordinates. Their score contribution at any input is at most $O(fD\sqrt q)\le\upsilon b/2$ by choosing $c$ small, using $b\ge\epsilon q$ and ${q_0}\le q$. For each remaining column the first two conjugate families give $f(\deg P+\deg R)$ distinct simple roots, whereas the conjugates of the last function in~\eqref{eq:I5:13} cover at most $f\deg R$ of them. Thus a root survives, and conjugating it back gives a finite $\alpha$ in a first or second fiber of index zero, in no other fiber and at no conjugate pole.

Away from zeros and poles, expand the three $\cubeind$ factors into eight terms, each a bounded coefficient times $\varkappa(W)$, with $W$ the product in~\eqref{eq:I5:13} raised factorwise to exponents $1$ or $2$. The chosen $\alpha$ satisfies Lemma~\ref{res:I5:4} for every such term. For a second column $(y',w')$, unless a conjugate fiber of that column contains $\alpha$, the same witness works for every product of a first-column term and a complex conjugate second-column term (use a quotient for the character). For each of the three fiber types and each conjugation index, the equation at $\alpha$ specifies at most one $y'$ or $w'$, hence at most one column by the matching property. Thus only $O(f)$ second columns are exceptional for each first column. All poles are already avoided at the witness. The rational products have $O(D)$ distinct finite zeros and poles; discrepancies from the expansions at zeros or poles cost $O(D)$ inputs per comparison. Set the score to zero at undefined parameters of \eqref{eq:I5:11}.

Denote the score summed over retained columns by $S^*(\zeta)$. Expanding its square using~\eqref{eq:I5:9} for ordinary comparisons and the trivial bound ${q_0}$ for the exceptions gives
\[
\sum_{\zeta\in \mathbb K}|S^*(\zeta)|^2\ll bf{q_0}+b^2 fD\sqrt{q_0}.
\]

Every parameter counted in~\eqref{eq:I5:12} has $|S^*|\ge\upsilon b/2$. Divide by $(\upsilon b/2)^2$ and use ${q_0}/b\le1/\epsilon$ to obtain \eqref{eq:I5:12}.
\end{proof}

\begin{corollary}\label{res:I5:6}
Suppose along a sequence $q\to\infty$ at least $\lambda b$ rows of $U$, for fixed $\lambda>0$, belong to a union of curves \eqref{eq:I5:11}, with subfields and degrees allowed to vary from curve to curve, and
\begin{equation}\label{eq:I5:16}
\sum_i f_i D_i\sqrt{q_i}=o(q).
\end{equation}
Then $\limsup \Sigma(U)/b^2\le (1-\lambda)2/27$. If the covered fraction tends to one, $\Sigma(U)/b^2\to0$.
\end{corollary}

\begin{proof}
For any fixed $\upsilon>0$, Lemma~\ref{res:I5:5} gives only $o(q)$ covered rows of absolute score at least $\upsilon b$. Since all scores have modulus at most $b$, the covered total is $o(b^2)$ by letting $\upsilon\downarrow0$. Apply the subcollection upper bound after Lemma~\ref{res:I5:1} to the remaining rows. If only $o(b)$ remain, their absolute total is also $o(b^2)$.
\end{proof}

For example, on $q={q_0}^2$ with $F=\mathbb K+\varpi \mathbb K$, $\varpi\notin \mathbb K$, allow the mate on each line $u+\varpi \mathbb K$ to be $x\mapsto x+d_u$ with an arbitrary $d_u\in F$. Omit $d_u=0$ as impossible for a matched row. Use $P(T)=u+\varpi T$, $R(T)=P(T)+d_u$, $r=r'=0$. The cost in~\eqref{eq:I5:16} is at most $2{q_0}^{3/2}=o(q)$; one can even use $o(\sqrt{q_0})$ such choices per line uniformly. This covers dense matchings whose overlaps are as small as those of linked matchings in Theorem~\ref{res:I4:5}. Take ${q_0}$ an odd prime other than three, $d_u=\varpi u^2$ for $u\ne0$, and take $x=u+\varpi k u^2$ for $k=0,2,\dots,{q_0}-3$. Consecutive $k,k+1$ use distinct entries without repetition, giving $b=({q_0}-1)^2/2$. In a difference of two pairs the horizontal components of the two shifts must coincide, say with value $a$. For $a\ne0$ the difference of their vertical components determines the starting horizontal coordinate $u$ by $(u+a)^2-u^2$, so the multiplicity is at most ${q_0}$. For $a=0$ only the ${q_0}$ equal vertical shifts occur. Their energy is at most ${q_0}b^2$, and the others contribute at most ${q_0}\sum r={q_0}b^2$. Thus $E_+(U)\le2b^2\sqrt q$, while $\Sigma(U)/b^2\to0$.

\subsection{Proof of Proposition~\ref{h:matching}}

The following statement contains Proposition~\ref{h:matching} and adds the bound for covered matchings.

\begin{proposition}\label{th:9c}
Let $q=p^n\equiv1\pmod6$ tend to infinity, and let $U\subset F^2$ be an oriented matching with $b\coloneqq|U|\ge\epsilon q$ for fixed $\epsilon>0$. Then
\[
 \limsup_{q\to\infty}\frac{\Sigma(U)}{b^2}\le\frac{2}{27}.
\]
If the ratio tends to $2/27$, the first projection of $U$ and a suitable ordered sample of $O(\log q)$ columns (pairs from $U$, with replacement) determine the mates at all but $o(q)$ first endpoints.

For a separate bound, suppose that at least a fixed fraction $\lambda>0$ of the pairs are covered, at finite values, by parametrizations
\[
 \bigl(P_i(\zeta)^{p^{r_i}},R_i(\zeta)^{p^{r'_i}}\bigr),\qquad
 \zeta\in\mathbb F_{q_i}\subset F,\quad q_i=p^{e_i},\quad q=q_i^{f_i}.
\]
Here $P_i,R_i$ are nonconstant rational maps over $F$ of nonzero derivative and degree at most $D_i$, with $0\le r_i,r'_i<e_i$ and $(P_i,r_i)\ne(R_i,r'_i)$. If $\sum_i f_iD_i\sqrt{q_i}=o(q)$, then
\[
 \limsup_{q\to\infty}\frac{\Sigma(U)}{b^2}\le (1-\lambda)\frac{2}{27}.
\]
\end{proposition}

\begin{proof}
Let $a,c,d$ be the cube indicators of $x-y,z-y,z-w$, respectively. Checking the four possible values of $a+c+d$ gives
\[
 (a-1/3)(c-1/3)(d-1/3)
 =\frac{2}{27}+\frac{a+c+d-1}{9}-\frac{1_{a+c+d=2}}{3}.
\]
By Lemma~\ref{res:I5:1} and its proof, the sum over rows of the absolute row sums of the linear term is $O_\epsilon(b^2q^{-1/4})$. Dropping the nonpositive last term proves the first bound. If the ratio tends to $2/27$, apply Corollary~\ref{res:I5:3} with the sample pool equal to $U$ itself, which has size at least $\epsilon q$. This gives the stated recovery from the first projection and the ordered sample.

For the covering assertion, fix $\upsilon>0$. We use Lemma~\ref{res:I5:5}. Summing the parameter counts over the curves, we find that the number of covered rows $(x,z)$ for which
\[
 \left|\sum_{(y,w)\in U} \cubeind(x-y)\cubeind(z-y)\cubeind(z-w)\right|\ge\upsilon b
\]
is $O_{\epsilon,\upsilon}(\sum_i f_iD_i\sqrt{q_i})=o(q)$. Each such row contributes at most $b$ in absolute value, while the other covered rows contribute at most $\upsilon b^2$ in total absolute value. Since $b\ge\epsilon q$, letting $\upsilon$ decrease to zero gives $o(b^2)$ for the covered rows. On the at most $(1-\lambda)b$ remaining rows the same absolute-sum estimate for the linear term applies. Summing the constant term over those rows gives at most $(1-\lambda)2b^2/27$, as in Corollary~\ref{res:I5:6}. This proves the improved bound.
\end{proof}
\section{Open problems}\label{sec:open}

The exact value of $\chi_a(G_3(q))$ remains open, and so does its leading coefficient, which Timmons~\cite[\S1]{T} raised for every $k\ge3$. Theorem~\ref{h:asymptotic} shows that $\chi_a(G_3(q))\ge(q+2)/3+\lfloor\sqrt q/(20\log q)\rfloor$ when $q=t^2$ for an odd prime power $t\ge2541$ with $t\equiv2,5\pmod9$, and Theorem~\ref{h:fourth} bounds $\chi_a(G_3(q))$ by $q/2-\sqrt q/12+1/2$ when $q=t^4$ for an odd prime power $t\equiv2\pmod3$. It is not known whether $\chi_a(G_3(q))>(q+2)/3$ for infinitely many primes $q$, or for infinitely many $q$ that are not squares.

By the discussion before Proposition~\ref{h:dichotomy}, a proof that every linked matching in $G_3(q)$ has size $o(q)$ as $q\to\infty$ would show that the leading coefficient is $1/3$. Theorems~\ref{res:I4:3} and~\ref{res:I4:5} exclude linked matchings with many repeated differences or ratios, but the bound $E_+(U)\ll b^2\sqrt q$ is consistent with $b\asymp q$. Since dense linked matchings are saturating, a strict inequality $\limsup\Sigma(U)/b^2<2/27$ for dense oriented matchings obeying the overlap and energy bounds of Theorem~\ref{res:I4:5} would answer the question. By Lemma~\ref{res:I5:1}, such an inequality is equivalent to a positive lower bound for the proportion of bad comparisons. Proposition~\ref{th:9c} gives the strict inequality when a positive proportion of the matching lies on curves over subfields of small total weighted degree, and Corollary~\ref{res:I5:3} shows that along a saturating sequence a sample of $O(\log q)$ pairs determines almost every partner. It is open whether this recovery can be converted into a cover by such curves.

Finally, Theorem~\ref{h:templates} bounds the contribution of a single template of bounded degree with nonzero derivatives, while the colorings of Theorem~\ref{h:cubic} are described by a map of growing degree and zero derivative. Colorings with more than $(q+2)/3$ classes therefore need not be described by rational parametrizations of small degree, and it is open which structure, if any, such colorings must have.

\end{document}